\documentclass[final,3p]{elsarticle}
\usepackage{times}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Haining Yin},pdftitle={Sharp Guarantees and Extremal Instances for the One-Extra-Item Rule in Unbounded Knapsack},pdfsubject={Worst-case analysis in unbounded knapsack},pdfkeywords={Unbounded knapsack, extremal instances, restart strategies}}
\makeatletter
\let\ps@pprintTitle\ps@plain
\makeatother
\newcommand{\digest}{\texttt{e4ec100c7b91672a5baaff137a44bbf7}\allowbreak\texttt{522a6952567eff8f4d665b79c89b5279}}
\begin{document}
\begin{frontmatter}
\title{Sharp Guarantees and Extremal Instances\\for the One-Extra-Item Rule in Unbounded Knapsack}
\author{Haining Yin}
\ead{robotdawn@hotmail.com}

\begin{abstract}
The one-extra-item rule for unbounded knapsack fills the knapsack with copies of one type, adds the most profitable item that still fits, if any, and returns the best result over all main types. At integer capacity $B$ it retains a sharp fraction $B/(B+c_B)$ of optimal profit, where $c_B=\max\{0,\lfloor(B-1)/2\rfloor-1\}$. We characterize equality and analyze a two-scan variant. With minimum weight $A$, how many distinct weights are needed to realize the worst ratio of optimal profit to the rule's profit? Write $a=\log_2 A$. The maximum $s(A)$ of this minimum over capacities lies between $a-\log_2 a-O(1)$ and $a+O(1)$. The first maximizing capacity satisfies $\log_A C_*(A)=\Omega(\sqrt{a/\log_2 a})$. Up to any fixed multiple of $A^2$, at most $(2/3)a+O(\log a)$ weights suffice. Allowing additive error $A^{-2}$ in the ratio gives the same support bound over all capacities. At capacity $C$, with $Q=C/A$, the sharp uniform error orders using two, three and four weights are $Q^{-1}$, $Q^{-3/2}$ and $Q^{-2}$. For any fixed error strictly between zero and $1/28$, exactly three weights eventually suffice in the worst case over capacities. The ratio also determines the maximum probability loss for periodic restarts by a deadline.
\end{abstract}

\end{frontmatter}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\section{Introduction}

A sawmill cuts as many pieces of one length as it can, then uses the offcut for one more piece if profitable. How well can it do if it tries every length as the main choice? We study this one-extra-item rule for unbounded knapsack. The same restriction arises when a randomized search restarts at a fixed cutoff and makes one last, possibly shorter, attempt.

We measure performance by the ratio $Z/H$ of optimal profit to the profit earned by the rule. With unit weights allowed, two types realize the worst performance at every capacity where the rule can lose. A lower bound on weights changes the size of the smallest example. Suppose every weight is at least $37$. Up to capacity $718$, four types always suffice to realize the worst ratio. At $719$ and $720$, exactly five types are needed even if we may redesign every weight and profit. At $720$ restricting the menu to four types changes the ratio by only $1/2907$. Section~7 and Appendix~D give exact certificates.

\textbf{How large must the capacity be?} Write $s(C,A)$ for the fewest distinct weights realizing the worst ratio at capacity $C$ when every weight is at least $A$, and $s(A)$ for the maximum over capacities. With $a=\log_2 A$ we have $s(A)=a+O(\log a)$. Section~6.2 gives two examples requiring six weights. One uses the 24-bit capacity $10\,348\,440$. The other, with $A=269$, uses $510$ bits and illustrates the general construction.

Theorem~9 gives a constraint on \emph{every} construction. For $C\le A^b$ the coefficient of $a$ in the support bound falls below one by at least a constant times $b^{-2}$, up to an additive $O(\log a)$. Hence the first capacity $C_*(A)$ attaining $s(A)$ satisfies
\[
 \log_A C_*(A)\gg\sqrt{a/\log_2 a}.
\]
The proof counts weights just above $A$ for which $C$ has a remainder just below $A$. Each such weight permits a comparison packing. Its profit forces the weights in an optimal residual packing into a short interval, limiting their number. Up to any fixed multiple of $A^2$, grouping frequencies by their nearest integer slope reduces the leading coefficient to at most $2/3$ (Proposition~9.1).

\textbf{How precise must the ratio be?} Write $s_\varepsilon(A)$ for the maximum over $C\ge A$ of the fewest weights needed to bring $Z/H$ within $\varepsilon$ of the worst ratio. The two limits do not commute.

\[
\lim_{\varepsilon\downarrow0}\lim_{A\to\infty}s_\varepsilon(A)=3,
\qquad
\lim_{A\to\infty}\lim_{\varepsilon\downarrow0}s_\varepsilon(A)=+\infty.
\]

For any fixed $0<\varepsilon<1/28$, three weights are eventually necessary and sufficient in the worst case (Theorem 12). At fixed $A$, a capacity attaining $s(A)=s_0(A)$ has a positive gap to every smaller menu. Thus $s_\varepsilon(A)$ eventually equals $s(A)$ as $\varepsilon$ decreases to zero, and $s(A)\sim\log_2 A$ by Theorem 8. Corollary~10.1 quantifies how rapidly the tolerance for retaining $s(A)$ tends to zero. Corollary~11.2 treats a shrinking tolerance. At $A^{-2}$ the upper limit of $s_{A^{-2}}(A)/s(A)$ is at most $2/3$, whereas an error of $2^{-D_0 A}$ for a sufficiently large constant $D_0$ recovers the full leading term.

With three weights the sharp uniform error has order $(A/C)^{3/2}$. A matching example uses three consecutive light weights $A,A+1,A+2$ and one heavy item. With four weights the order falls to $(A/C)^2$. Appendix C gives a constant-operation formula for $4A<C\le A^{3/2}$ and the two-weight threshold for every $A$.

Let $B$ be a positive integer. Each of $N$ types $(w_i,v_i)$ has positive integer weight, finite nonnegative profit and unlimited supply. Unused capacity is allowed. Discard types heavier than $B$. Write $Z$ for optimal profit and $g(d)$ for the best profit of a single item of weight at most $d$, or zero if none fits. The one-extra-item rule earns
\begin{equation}
H=\max_i\{\lfloor B/w_i\rfloor v_i+g(B\bmod w_i)\}.
\end{equation}

Take $H=0$ for the empty menu. Sorting by weight, storing prefix maxima and searching for each remainder takes $O(N\log N)$ comparisons and arithmetic operations and $O(N)$ space.

\textbf{Theorem 1.} Put $R=\lfloor(B-1)/2\rfloor$, $c_B=\max\{0,R-1\}$ and $\rho_B=1+c_B/B$. Every menu satisfies $Z\le\rho_B H$. The coefficient is sharp at each capacity.

\textbf{Prior work and the choice of a second type.} A total-value greedy algorithm selects a type maximizing $\lfloor b/w_i\rfloor v_i$ at the current capacity $b$, takes all these copies, and repeats on the new remainder. Kohli and Krishnamurti~\cite[Section 2 and Theorem 2]{Kohli1992} analyze this algorithm. Their bound for multiplicity parameter one is about $0.59136$. The pure-copy inequalities they use also enter our proofs. Iyer~\cite[Sections 2.3.4--2.3.5]{Iyer1997} discusses the heuristics of White~\cite{White1991} and~\cite{White1992} and describes Heuristic A of Lai~\cite{Lai1993} as a current-capacity total-value rule with a guarantee of at least $4/7$. We rely on Iyer for this description.

Our rule compares every possible main type and allows only one additional item. At $B=5$, the menu $(2,3),(3,4)$ gives $H=7$ while total-value greedy earns six. At $B=9$, $(1,1),(5,11)$ gives $H=12$ while total-value greedy earns fifteen. Neither score bounds the other. These examples distinguish the algorithms. They do not preclude common proof techniques.

The limiting constant $2/3$ already occurs in Kohli and Krishnamurti~\cite{Kohli1995}. Their composite rule $J$ takes the better of repeated filling in density order and in decreasing order of the initial $\lfloor B/w_i\rfloor v_i$. On the two preceding examples $J$ also earns six and fifteen, respectively. Appendix A.4 explains why the analysis of the second type changes. See~\cite[pp. 94--95]{Martello1990} and~\cite[Section 8.5]{Kellerer2004} for other greedy rules. A bound on the number of types alone~\cite{Chirkov2006} permits all four extra units in the second example.

Sections 2 and 3 give the equality cases and a variant with a fixed backup item. Sections 4 and 5 reduce the search over menus to an exact finite calculation. Section 6 asks how many types every extremal menu must contain and how the answer depends on capacity. Section 7 quantifies the support needed at a prescribed accuracy. Section 8 applies the results to restarts. Appendix~D certifies the first five-weight example at $A=37$.

\section{Sharpness and all equality cases}

For a finite nondecreasing table $g$ with $g(0)=0$, let $S$ be the maximum of $\sum_i g(d_i)$ over partitions of $B$. Put $F=\max_d P_d$ where $P_d=\lfloor B/d\rfloor g(d)+g(B\bmod d)$ for $1\le d\le B$.

\textbf{Lemma 1.} For the function in Section 1, $S=Z$ and $F=H$. Every such table arises from the types $(d,g(d))$. Indeed, a packing gives a partition by padding with units, and each part can be realized by at most one item. Taking $d=w_i$ gives $F\ge H$. Conversely if $g(d)>0$, choose a type of weight at most $d$ earning $g(d)$. Either the same number of copies fits with at least as much room left, or the additional copy covers the profit of the remainder. Thus $H\ge P_d$.

\textbf{Theorem 2.} For $B\ge5$ and $F>0$, equality $S=\rho_B F$ holds exactly for the profiles in Table~\ref{tab:1}, with $a=F/B$ and $h=B-R$.

\begin{table}[!htb]
\centering\small
\caption{Admissible profits for equality at capacity $B$.}\label{tab:1}
\begin{tabular}{@{}lc@{}}
\toprule
Length $d$ & Allowed $g(d)$ \\
\midrule
$1\le d\le R$ & $a$ \\
$d=B/2$ for even $B$ & $a\le g(d)\le Ba/2$ \\
$h\le d<B$ & $(B-1)a$ \\
$d=B$ & $(B-1)a\le g(d)\le Ba$ \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Proof of Theorems 1 and 2.} If $F=0$, all profits vanish. Assume $F>0$. For $B\le4$ every partition is periodic or consists of $2+1+1$ at $B=4$, bounded by $F/2+2F/4$. Now let $B\ge5$. If an optimal partition has no part above $B/2$, it yields an optimum with $m=2$ in Theorem 3 below. Thus $S/F\le1+(K-1)/(3K)$ with $K=\lfloor B/3\rfloor$. This is strictly below $\rho_B$ for $B\ge12$ since $c_B\ge B/3$, and directly for $5\le B\le11$ except $B=6$. At six every eligible weight divides six, so $S\le F$.

Otherwise write $x>B/2$ for the largest part, $T=B-x\le R$ and $y$ for the second largest. We may assume at least three parts since one or two are periodic. The two largest earn at most $g(x)+g(T)\le F$. Each other part $d\le y$ earns at most $dF/(B-y+1)$ by pure copies. Hence
\begin{equation}
S/F\le1+(T-y)/(B-y+1)\le1+(T-1)/B\le\rho_B.
\end{equation}

The middle step uses $(y-1)(B-T+1)\ge0$. Equality forces $T=R$, $y=1$ and $g(1)=F/B$. Thus every optimum is $h$ and $R$ units. Since $g(h)+g(R)=g(h)+a=F$, monotonicity and $P_d\le F$ give exactly these restrictions. Conversely those restrictions give $F=Ba$ and the indicated optimum. Types $(1,a),(h,(B-1)a)$ suffice. For $B\le4$ one unit type suffices.

\section{What two scans can guarantee}

Suppose some optimum uses only types with $mw_i\le B$ for a given integer $m\ge1$. Write $K=\lfloor B/(m+1)\rfloor$ and $M=(m+1)K$. A first scan chooses any maximum-density type $(y,z)$ among the short types, those of weight at most $K$. A second scan tries every main type as before but uses only this backup item, once, if it fits. With no short type, keep just the pure packings. Write $L$ for the result. The two scans take $O(N)$ operations and constant extra space.

\textbf{Theorem 3.} Suppose $Z>0$. If there is no short type, $L=Z$. Otherwise
\begin{equation}
\frac HZ \ge \frac LZ \ge \frac{M}{M+K-1} > \frac{m+1}{m+2}.
\end{equation}

The last fraction is the infimum for both rules at each fixed $m$ as capacity varies. For $m=1$ this recovers the $2/3$ infimum in Theorem 1 in linear time. The two scans need not compute $H$.

\textbf{Proof.} Fix the promised optimum. Its $\ell$ long items have weights $K<x\le B/m$, so $\ell\le m$ and exactly $m$ copies of each fit. If no short type exists, $m$ copies of the best of these suffice. Otherwise divide profits by $L>0$ and set
\begin{equation}
q=\lfloor B/y\rfloor,\qquad p=z/y,\qquad \delta=(K-1)/M .
\end{equation}

Since $qz\le1$, we have $pB\le1+(y-1)/(qy)\le1+\delta$, using $y\le K$ and $q\ge m+1$. For each long item $(x,v)$ let $r=B-mx\le K$. If $r<y$, then $mv+pr\le1+(y-1)/(qy)$. If $r\ge y$, then $mv+z\le1$ and $p\le1/(B-y+1)$, giving
\begin{equation}
mv+pr\le1+\frac{r-y}{B-y+1}\le1+\frac{r-1}{B}\le1+\delta .
\end{equation}

The middle comparison follows from $(y-1)(B-r+1)\ge0$. Bounding short items by their density and keeping the original units on the left gives
\begin{equation}
Z/L\le (1-\ell/m)pB+\frac1m\sum_{i=1}^{\ell}(mv_i+p r_i)\le1+\delta.
\end{equation}

For sharpness take $t\ge3$, $B=(m+1)t-1$ and types $(1,1),(t,(B-1)/m)$. Both scores equal $B$. Each large item gains $(t-2)/m$ over its weight in units, so $Z=B+t-2$. Let $t$ tend to infinity.

The same limiting fraction occurs in~\cite[Theorem 2]{Kohli1995} when every type fits $m$ times. Here the weight condition concerns one optimum. For $m=1$ the worst ratio can be determined at every capacity. We have $L=Z$ for $B\le3$. For $B\ge4$, $\inf L/Z=2K/(3K-1)$ except at $B=5,9$, where it is $5/6,36/49$ respectively. Appendix A proves this and classifies equality in Theorem 3 for $m\ge2$.

At $B=4$, types $(1,1),(2,3),(3,6)$ give $L=6$ with backup weight two. The better choice of an extra unit after weight three gives $H=Z=7$.

\section{Optimizing over menus}

For a new capacity $C$, write $H_C$ for the one-extra-item score. Fix allowed weights $D\subseteq\{1,\ldots,C\}$ and an auxiliary capacity $0\le b\le C$. We seek the largest packing value at $b$ over menus supported in $D$ with $H_C\le1$. The normalization always uses $C$. Let $Z_b(T,v)$ be the usual unbounded optimum on weights $T$ with profits $v$.

\textbf{Theorem 4.} Enumerate the sets $T=\{d_1<\cdots<d_s\}\subseteq D$ with $\sum_i d_i\le b$ and all $2^s$ subset sums distinct. Set $v_0=0$ and compute, in order,
\begin{equation}
\begin{gathered}
q_i=\lfloor C/d_i\rfloor,\qquad r_i=C\bmod d_i,\\
j_i=\max(\{0\}\cup\{j:d_j\le r_i\}),\qquad v_i=\frac{1-v_{j_i}}{q_i}.
\end{gathered}
\end{equation}

The requested maximum is $\max_T Z_b(T,v)$. Include zero for the empty set. Each nonempty candidate has $H_C=1$, and $s\le\lfloor\log_2(b+1)\rfloor$.

\textbf{Proof.} Since $r_i<d_i$, the recursion is triangular. By induction the prices are positive, nondecreasing and at most $1/q_i$. While $q_i$ stays constant the remainders decrease. When it drops, every previous price is at most $1/(q_i+1)$, so $v_i\ge1/(q_i+1)$. Thus the best extra item for type $i$ earns $v_{j_i}$, proving feasibility.

Conversely, a maximum exists. Keep one price per allowed weight, using zero for absent weights. The feasible set is closed and bounded, and there are finitely many packings. Choose a maximizing menu and packing using as few distinct weights as possible. Delete unused types. Two distinct subsets of the used weights cannot sum to the same number. Cancel common weights. The two sides must have equal profit, or one exchange improves the packing. Repeating the exchange until one type disappears contradicts minimality. This support argument is related to~\cite[proof of Theorem 1]{Aliev2018}. Counting subset sums gives the stated size bound.

For this packing maximize its linear profit over $0\le v_1\le\cdots\le v_s$ and the $s$ inequalities $q_i v_i+v_{j_i}\le1$. An optimal packing of minimal support has strictly increasing positive prices, since a zero-price type can be deleted and a dominated one replaced by a lighter one. This applies at every maximizing price vector for the chosen packing. At an optimal vertex all order constraints are therefore slack. A vertex needs $s$ independent tight rows. Only $s$ remain, and their coefficient matrix is lower triangular with positive diagonal $q_i$. They therefore determine exactly the stated recursion.

\section{A minimum weight}

Let $\Gamma(C,A)$ be the maximum of $Z_C/H_C$ over menus with positive score and integer weights in $[A,C]$, where $2\le A\le C$. Equivalently, maximize $S/F$ on nondecreasing profit tables $u$ vanishing below $A$, with $F>0$. The equivalence follows from Lemma 1 by omitting the zero prefix. A packing may leave slack. In the partition version, absorb unused capacity and parts shorter than $A$ into a productive part.

\textbf{Theorem 5.} Up to capacity $4A$ Table~\ref{tab:2} gives the exact answers.

\begin{table}[!htb]
\centering\small
\caption{Worst ratio up to capacity $4A$.}\label{tab:2}
\begin{tabular}{@{}lcc@{}}
\toprule
Capacity & Minimum weight & $\Gamma(C,A)$ \\
\midrule
$A\le C\le3A$ & all $A$ & $1$ \\
$3A<C<4A$ & all $A$ & $7/6$ \\
$C=4A$ & $A=2$ & $1$ \\
$C=4A$ & $A=3$ & $13/12$ \\
$C=4A$ & $A\ge4$ & $7/6$ \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Proof.} One or two parts are periodic, by taking the longer part as the period. Up to $3A$ the only possible triple is $A+A+A$. Up to $4A$ the only quadruple is four copies of $A$. For a triple $x\ge y\ge z\ge A$ of sum $C\le4A$, we have $2x\le C$, $3z\le C$ and $2y+z\le C$. Thus $u(x)\le F/2$, $u(z)\le F/3$ and $2u(y)+u(z)\le F$. For the last inequality, if three copies of $y$ fit, use monotonicity. Otherwise the remainder covers $z$. We obtain
\begin{equation}
u(x)+u(y)+u(z)\le F/2+F/2+u(z)/2\le7F/6.
\end{equation}

Choose $d=A$ when $3A<C<4A$ and $d=A+1$ when $C=4A$ and $A\ge4$. Set $x=C-2d$. Then $d<x<2d$. The menu $(d,2),(x,3)$ has score six from either main type, and $x+d+d$ earns seven.

For $(C,A)=(8,2)$ the triple $4+2+2$ earns at most $F/2+2F/4$ and $3+3+2$ is periodic. For $(12,3)$, both $6+3+3$ and $4+4+4$ earn at most $F$. The remaining triple $5+4+3$ earns at most $(1/2+1/3+1/4)F$. The menu $(3,3),(4,4),(5,6)$ has score twelve and optimum thirteen.

For $C>4A$ take $(A,1),(C-2A,q-1)$ with $q=\lfloor C/A\rfloor$. The second weight exceeds $C/2$. The score is $q$, yet one large and two small items earn $q+1$.

\subsection{An exact formula above \texorpdfstring{$4A$}{4A}}

Write $R=\lfloor(C-1)/2\rfloor$ in this section. A heavy item has weight strictly greater than $C/2$.

\textbf{Theorem 6.} Let $C>4A$. Use the profits of Theorem 4, always computed at $C$. Then
\begin{equation}
\Gamma(C,A)=1+\max_T Z_{R-d}(T,v),\qquad d=\max T ,
\end{equation}
where the nonempty sets $T$ have minimum at least $A$, distinct subset sums and
\begin{equation}
d\le\min\{\lfloor R/2\rfloor,4A-4\},\qquad \sum_{w\in T}w+d\le R.
\end{equation}

\textbf{Proof, step 1.} We may seek a worst packing with a heavy item. To see why, normalize $H_C=1$. For any integer $A\le d<C/4$, set $q=\lfloor C/d\rfloor$ and $n=\lfloor R/d\rfloor\ge2$. The menu $(d,1/q),(C-R,1-1/q)$ has score one and earns $1+(n-1)/q$ with one heavy and $n$ light items. We bound every packing without a heavy item by one of these examples.

Call weights above $C/3$ large, those in $[C/4,C/3]$ medium and the rest small. Write $a,b$ for the large and medium counts. If a small item occurs, let $d$ be the weight of a densest one in this packing, of price $z$ and density $p=z/d$. Thus $qz\le1$ and $C\le2(n+1)d$. With no small item use $d=\lfloor(C-1)/4\rfloor$ and $p=z=0$.

If $a/2+b/3\le1$, assign each nonsmall item $(x,v)$ the number $j=2$ or $3$ according to its class. Then $r=C-jx<C/3\le nd$. Both $pC$ and $jv+pr$ are bounded by $1+(n-1)/q$. Indeed $pC\le1+1/q$. For $r<d$ use $jv\le1$ and $pr\le1/q$. For $r\ge d$ use $jv+z\le1$ and $p(r-d)\le(n-1)/q$. At $x=C/4$, four copies fit and $3v+z\le3/4+1/4$ still holds. As in Theorem 3, weight each item bound by $1/j$ and put the remaining weight on $pC$.

If $a/2+b/3>1$, four medium items can only be four copies of $C/4$ and earn at most one. The remaining cases are $(2,1)$ and $(1,2)$. The nonsmall profit is at most $7/6$. For $(1,2)$ use $1/2+2/3$. For $(2,1)$, two copies of the lighter large item leave room for the medium item, so the bound is $1/2+1/2+(1/3)/2$.

With no small item the last bound suffices, since $d=\lfloor(C-1)/4\rfloor\ge2$ gives $q\le6$. Otherwise the residual capacity $t$ satisfies $d\le t<C/6$. For $t<C/8$ we have $n\ge4$ and $q/6+t/d<7(n+1)/12\le n-1$, so $7/6+pt\le1+(n-1)/q$. If $t\ge C/8$, only $(1,2)$ is possible. Its large item $x$ and medium items $y\ge z'$ satisfy $2x+z'\le C$, since $2t+2y+z'\ge C$. The three profits sum to at most $1/2+1/3+(1/3)/2=1$. Finally $n\ge3$ and $t/d<(n+1)/3\le n-1$. This proves step 1.

\subsection{Why the remaining weights are bounded}

\textbf{Step 2.} Remove a heavy item and its largest companion from a maximizing packing. Their combined profit is at most one, by the test starting with the heavy item. Some items remain since $\Gamma>1$. If $d$ is the largest remaining weight, the survivors weigh at most $R-d$, so $2d\le R$. Apply Theorem 4 with $D=[A,d]$ and $b=R-d$. If the resulting support has maximum $d'<d$, the available capacity $R-d'$ only increases.

Conversely, for a candidate $T$ with maximum $d$, add weight $C-R$ with profit $1-v_s$. This keeps $H_C=1$ because no light type can add the new item and the new type can add a best light item. Pack the new item, one copy of $d$, and an optimal packing at $R-d$. This proves the formula without the cutoff $4A-4$.

\textbf{Step 3.} Pure copies bound the profit of any survivor of weight $w\le d$ by $w/(C-d+1)$. For $T=\{A\}$ the residual gain satisfies
\begin{equation}
\frac{\lfloor(R-A)/A\rfloor}{\lfloor C/A\rfloor}
\ge\frac{(R-2A+1)/A}{C/A}=\frac{R-2A+1}{C},
\end{equation}
since the integer remainder is at most $A-1$. A winning $d$ must therefore satisfy
\begin{equation}
\frac{R-d}{C-d+1}\ge\frac{R-2A+1}{C}.
\end{equation}

After cross multiplication the difference is $C(2A-1-d)+(R-2A+1)(d-1)$. Since $R<C/2$ and $d\ge2$, this is strictly less than $C(4A-3-d)/2$. Consequently $d\le4A-4$, completing the proof.

\subsection{Exact evaluation}

\textbf{Corollary 7.} The worst ratio $\Gamma(C,A)$ can be computed exactly in $A^{O(\log A)}$ times a polynomial in $\log C$ bit operations. For fixed $A$ it is eventually a rational function of $C$ on each residue class modulo
\begin{equation}
P=2\,\operatorname{lcm}(A,A+1,\ldots,4A-4).
\end{equation}

\textbf{Proof.} Distinct subset sums give $2^s\le1+s(4A-4)$, hence $s=O(\log A)$. Enumerate sets up to this size and test the subset sums. The recursive prices have a common denominator dividing $\prod_i q_i$. Their bit lengths are $O(s\log C)$.

For each set let $e$ be a densest weight. Take an optimum at $R-d$ with as many copies of $e$ as possible. It contains fewer than $e$ other items. Otherwise two of the first $e+1$ prefix weights of those items coincide modulo $e$. Exchanging the intervening items for copies of $e$ cannot lose profit~\cite{Chan2020}. Compute an ordinary knapsack table up to $\min\{R-d,(e-1)d\}$, then fill the remaining space at each entry with copies of $e$. This proves the time bound.

Fix a residue class. Eventually every candidate set passes the capacity test. Each $j_i$ is fixed, each $q_i$ affine in $C$, and each price rational in $C$. For every possible $e$ and every list of fewer than $e$ other items, the number of copies added is eventually affine because $2e$ divides $P$. These finitely many candidate values include an optimum, and the sign of any difference stabilizes. This proves the claim. The period here accounts for prices changing with capacity. Appendix B gives the first-order correction to $3/2$ and a closed formula for $A=2$.

\subsection{Three, four and five necessary weights}

A support restriction asks how well a smaller menu can do even if every profit and weight may be changed. The last column of Table~\ref{tab:3} is the exact maximum with at most one fewer weight than indicated. All fractions in the two rightmost columns are ratios of optimum to heuristic.

\begin{table}[!htb]
\centering\small
\caption{The exact effect of removing one weight from the type limit.}\label{tab:3}
\begin{tabular}{@{}lccc@{}}
\toprule
$(C,A)$ & Weights required & $\Gamma(C,A)$ & With one fewer \\
\midrule
$(23,3)$ & $3$ & $46/35$ & $9/7$ \\
$(59,6)$ & $4$ & $695/504$ & $11/8$ \\
$(720,37)$ & $5$ & $33923/23256$ & $35/24$ \\
\bottomrule
\end{tabular}
\end{table}

In each row normalize to $H_C=1$ and remove a heavy item together with a largest companion as in Theorem 6. Their profit is at most one. We also bound the case without a heavy item separately.

\textbf{Three weights.} At $C=23,A=3$ step 1 gives at most $1+2/7$ without a heavy item. After deletion, $d=3$ or $5$ allows at most $2/7$ extra. At $d=4$ the only possible improvement is $4+3$. Writing prices by weight, $5v_4+v_3\le1$ since five fours leave three. Thus $v_4+v_3\le(1+4v_3)/5\le11/35$. The types $(3,5),(4,6),(12,29)$ attain $46/35$ with $12+4+4+3$. At most two types cannot make this improvement. Weight $3$ and its heavy partner in step 1 attain $9/7$.

\textbf{Four weights.} At $C=59,A=6$, step 1 gives at most $1+3/8$ since $n\le4$ and $q\ge2n$. Taking $d=7$ in that step attains this bound with two types. After deletion the survivors weigh at most $29-d$. At most three fit. One earns at most $1/4$ since $d\le14$. For two, $d\le11$. If $d\le9$ their sum is at most $2/6$, and otherwise the other weight is at most $29-2d\le9$, giving at most $1/5+1/6<3/8$.

For three survivors, $2d+12\le29$, so $d\le8$. Beating $3/8$ requires $d=8$. The two others have total weight at most thirteen, so they are either $6,6$ or $6,7$. Only $8,7,6$ can improve, with total profit at most $1/7+1/8+1/9=191/504$. The three remainders $3,3,5$ are less than six, so these prices are compatible. Adding $(30,6/7)$ and one companion of weight eight attains the bound and forces four distinct weights.

\textbf{Five types at a moderate capacity.} At $C=720$ and $A=37$ we have $\Gamma=33923/23256$. With at most four types the maximum is $35/24$, smaller by $1/2907$. The following weights and respective profits attain the larger value.
\begin{equation}
(37,38,41,43,361),\qquad (2448,2584,2736,2907,43605).
\end{equation}

Every main choice gives $46512$. Multiplicities $(1,4,1,3,1)$ fill all $720$ units and earn $67846$. For the smaller value take $(38,8),(43,9),(361,135)$ with multiplicities $(6,3,1)$. These leave two units unused.

\textbf{Why a fifth weight is necessary.} Step 1 of Theorem 6 gives at most $1+4/9$ without a heavy item because $n\le9$ and $q\ge2n$. With a heavy item, delete it and its largest companion as in step 2. The deleted profit is at most one. A packing with at most two items already earns at most one.

Let $d$ be the largest surviving weight. The survivors fit in $359-d$. Each weight $w$ earns at most $1/\lfloor720/w\rfloor$. If $d\ge53$, step 3 gives at most $306/668$ extra. For $d=52$ the upper bound is $307/676$. For $46\le d\le51$ it is $313/684$. The last two bounds use the minima $676$ and $684$ of $w\lfloor720/w\rfloor$ for $37\le w\le52$ and $37\le w\le51$, respectively. All three bounds are below $11/24$.

For $d\le45$, group weights by the quotient $\lfloor720/w\rfloor$ and reduce each to the smallest eligible weight with that quotient. This only relaxes the weight constraint. In units of $1/46512$, the profit bounds for weights $37,38,41,43$ are $2448,2584,2736,2907$. At most eight items fit, and seven earn at most $7/16<11/24$. Eight items from the first two classes earn at most $8/18$.

For eight survivors, let $a,x,y$ count the classes $37,41,43$. Relative to eight copies of weight $38$, the extra weight is $3x+5y-a$. Here $x+y>0$, so $d\ge41$. Thus the change is at most $359-41-8\cdot38=14$. For $y>0$ we have $d\ge43$, reducing the allowance to $12$. The price bound increases by $152x+323y-136a$ in the same units. At fixed $x,y$ use the smallest feasible $a$ and require $a+x+y\le8$. Table~\ref{tab:4} lists the possibilities.

\begin{table}[!htb]
\centering\small
\caption{Upper bounds on the increase when at most eight light items are used.}\label{tab:4}
\begin{tabular}{@{}lccc@{}}
\toprule
$y$ & Feasible $x$ & Smallest $a$ & Maximum increase \\
\midrule
$0$ & $0,\ldots,5$ & $\max\{0,3x-14\}$ & $624$ \\
$1$ & $0,\ldots,3$ & $\max\{0,3x-7\}$ & $627$ \\
$2$ & $0,1,2$ & $\max\{0,3x-2\}$ & $662$ \\
$3$ & $0$ & $3$ & $561$ \\
\bottomrule
\end{tabular}
\end{table}

For $y\ge4$, even $a=8-y$ cannot offset $5y$. Beating $11/24$ requires an increase above $646$. For $y=2$ the three maxima at $x=0,1,2$ are $646,662,406$. Raising $a$ by one costs $136$. Thus only $(a,x,y)=(1,1,2)$ works. It uses all four light classes and earns at most $(8\cdot2584+662)/46512=10667/23256$ extra. Rounding cannot increase the number of distinct weights. The heavy item weighs at least $361$, so it adds a fifth type regardless of whether its deleted companion repeats a surviving weight. This proves both claims.

\section{How many weights does an extremal menu need?}

Let $s(C,A)$ be the fewest distinct weights in any menu attaining $\Gamma(C,A)$, and let $s(A)=\max_{C\ge A}s(C,A)$. This maximum exists by Theorems 5 and 6. We may change every weight and every profit when minimizing the number of types. A large support in one fixed integer program, even for its unique optimum as in~\cite[Theorem 3]{Berndt2023}, would leave open the possibility of a smaller menu with the same ratio.

\textbf{Theorem 8.} Write $a=\log_2 A$. As $A$ tends to infinity through the integers,
\begin{equation}
a-\log_2 a-O(1)\ \le\ s(A)\ \le\ a+O(1).
\end{equation}

For all $A\ge2$ and $A\le C\le A^{3/2}$ one has $s(C,A)\le3$. For the lower bound there are infinitely many admissible capacities for each sufficiently large $A$.

The upper bound uses two different consequences of optimality. At small capacities a pair of weights with prescribed quotients forces a narrow range of quotients. At large capacities some weight occurs often enough to allow exchanges modulo that weight. For the lower bound we arrange the remainders at the same capacity to make one particular residual packing indispensable.

\subsection{The upper bound}

For $C>4A$ put $Q=C/A$ and $Y=\Gamma(C,A)-1$. We use the residual formulation from Theorem 6. A residual packing has total weight $W$ and largest used weight $d$, with $W+d\le R$. Its menu must satisfy $H_C\le1$. For any nonempty packing, discard unused types. Take a copy of a most profitable remaining type as companion and a heavy item of weight $C-R$ priced at one minus the companion profit. The companion weighs at most $d$. Conversely the two deleted items earn at most one. Hence $Y$ is exactly the best residual profit.

Among maximizers choose a packing using the fewest distinct weights, say $m$, and discard unused types. By the exchange and vertex arguments in Theorem 4 we can use strictly increasing prices satisfying the triangular recursion. Changing prices for this fixed packing preserves its feasibility. Its subset sums are distinct. Step 3 of Theorem 6 applies to every such winner, so $d\le4A-4$ and $m=O(\log A)$. In particular $s(C,A)\le m+1$. Let $w_i$ be the used weights in increasing order, with positive multiplicities $x_i$. Thus $W=\sum_i x_i w_i$. Summing the pure-copy bounds with multiplicity gives
\begin{equation}\label{eq:pure}
Y\le\sum_i\frac{x_i}{\lfloor C/w_i\rfloor}
\le\frac{R-d}{C-d+1}<\frac12-\frac{d}{2C}.
\end{equation}

\textbf{Small capacities.} We show that $Q\le\sqrt A$ implies $s(C,A)\le3$. Moreover, restricting the menu to two types loses at most $1/28$ in the worst ratio. For $C\le4A$ use Theorem 5. Its exceptional pair $(12,3)$ is outside this range of $Q$. For $C>4A$ suppose $m\ge2$, since a single residual type suffices for a two-type menu.

Write $u$ for the lightest residual weight, $p=\lfloor C/u\rfloor$, and $N_0$ for the number of residual copies plus one companion of weight $d$. We have $u\ge A\ge Q^2\ge p^2$, $N_0\ge3$, $N_0u<C/2$ and $p\ge6$. The first price is $1/p$. Put $q=p-2$ for odd $p$ and $q=p-3$ for even $p$.

\textbf{A comparison using two light weights.} Choose a new light menu with
\begin{equation}
y=\lfloor C/(q+2)\rfloor+1,\qquad z=\lfloor(C-y)/q\rfloor+1.
\end{equation}

Since $C\ge(q+2)^3$, we have $y\ge u$, $\lfloor C/y\rfloor=q+1$ and
\begin{equation}
z-y>\frac{C-(q+1)y}{q}\ge\frac{(q+2)^2-(q+1)}q>q.
\end{equation}

Also $y-q\le C-qz<y$. Both remainders are below $y$, so we may assign the pure prices $1/(q+1),1/q$ simultaneously. Since $(q-1)z+2y<C$, we can take $(q-1)/2$ copies of $z$ and one $y$, then reserve one $z$ for the companion. At $q=3$ only $y$ remains and a companion of weight $y$ fits as well. Completion gives
\begin{equation}
Y\ge V_q=\frac{q-3}{2q}+\frac1{q+1}
=\frac12-\frac{q+3}{2q(q+1)}.
\end{equation}

\textbf{The count is forced.} First $d<11u/6$. For $p\le8$ use $2d+(N_0-2)u<C/2$. For $p=9,10$ the same argument works if $N_0\ge4$, while $N_0=3$ gives $Y\le1/p+1/4<V_7$ since $d<C/4$. For $p\ge11$, use $q\ge p-3$ and the pure-copy upper bound to obtain
\begin{equation}
d/u<(p+1)(q+3)/(q(q+1))\le (p+1)p/((p-3)(p-2))\le11/6 .
\end{equation}

Each used weight $w$ now has price at most $w/(C-u)$. This follows from its pure price if $r_w=C\bmod w<u$. Otherwise the main-item test admits $u$, worth $1/p\ge u/C$, and $r_w<d<11u/6\le(2-u/C)u$. Hence $(1-u/C)w/(C-r_w)\le w/(C-u)$. Keeping one copy of $u$ at its actual price gives
\begin{equation}
Y<\frac12+\frac1p-\frac{d+u/2}{C-u}.
\end{equation}

Whenever $d>C/j$, this gives $Y<U_j=1/2+1/(2p)-(1+1/p)/j$ because $u/(C-u)>1/p$. For $j=q$, we have $V_q-U_q=((p-q)(q-1)+2)/(2pq(q+1))>0$. Thus all quotients are at least $q$. If $N_0\le(q+1)/2$, then $Y\le1/p+(N_0-2)/q<V_q$. Since $N_0<(p+1)/2$, necessarily $p$ is even and $N_0=p/2$.

\textbf{Rounding the next weight.} Put $\nu=C-pu>0$ and $b=\lfloor\nu/(p-1)\rfloor+1$. If $(p-2)b<\nu$, then $(p-2)/2$ copies of $u+b$ and one $u$ fit below $C/2$. As $u-p+1\le C-(p-1)(u+b)<u$, both pure prices coexist. Reserving one largest copy gives
\begin{equation}
Y\ge\frac{p-4}{2(p-1)}+\frac1p.
\end{equation}

This forces $d\le C/(p-1)$ by the preceding upper bound. Indeed the display exceeds $U_{p-1}$ by $1/(2p(p-1))$.

If $(p-2)b\ge\nu$, put $\gamma=\nu/(p-2)$. Combining $(p-1)(b-1)\le\nu\le(p-2)b$ gives $b\le p-1$, so $u\ge p^2>p(p-1)\ge p\gamma$. Assign each copy, including the companion, the integer $t=p-\lfloor C/w\rfloor$. Every $w>u$ has $t\ge1$ by strict price ordering. For $t=1$ the remainder cannot admit $u$, since the price would be at most $(1-1/p)/(p-1)=1/p$. Thus $w-u\ge b$. For $t\ge2$, use $u>p\gamma$ to get
\begin{equation}
w-u>\frac{(t-1)u+\nu}{p-t+1}>\frac{tp-2}{p-t+1}\gamma\ge t\gamma.
\end{equation}

The offsets sum to less than $C/2-N_0u=\nu/2$. Thus the sum $K$ of the integers $t$ is less than $\nu/(2\gamma)=p/2-1$, so $K\le p/2-2$. Their maximum $h$ occurs at least twice. If $h\ge2$ then $p\ge12$. Removing the companion and using the gain $1/(p-t)-1/p$ as an upper bound on each price increase gives
\begin{equation}
p(Y-1/2+1/p)\le\frac{K-h}{p-h}
\le\frac{p/2-4}{p-2}\le p(V_{p-3}-1/2+1/p).
\end{equation}

The last difference is $(p-12)/(2(p-3)(p-2))$. In this case the feasible comparison giving $V_{p-3}$ is optimal and uses at most two light types.

In all other cases the quotients are $p$ and possibly $p-1$. A weight above $u$ must have quotient $p-1$ and admit no extra item, so the recursion assigns it price $1/(p-1)$. Strict price ordering allows at most one such weight. Completion gives the claimed three types. In every case $Y\le(p-4)/(2(p-1))+1/p$, since $V_{p-3}$ is smaller. Taking $p/2$ copies of $u$ including the companion gives a two-type comparison with gain $1/2-1/p$. The loss is at most
\begin{equation}
\frac{p-4}{2p(p-1)}\le\frac1{28},
\end{equation}
because $(p-7)(p-8)\ge0$ for integer $p$. Section 7.5 will show that both bounds are sharp.

\textbf{Large capacities.} If $Q>\sqrt A$, for all sufficiently large $A$ some weight $e$ occurs at least $4m$ times. Otherwise $W<16Am^2$ and $Y\le W/(C-d+1)=o(1)$ uniformly in this range. Yet the singleton $A$ gives $Y\ge(R-2A+1)/C=1/2-o(1)$ as a lower estimate.

All subset sums of the other $m-1$ weights are distinct modulo $e$. Otherwise cancel common terms in two colliding subsets. Their weight difference is $je$ for some integer $j$ with $|j|e\le(m-1)d<4me$. Add $|j|$ copies of $e$ to the lighter side. The two disjoint bundles now have the same weight and either can be removed from the original packing, so optimality forces equal profit. Repeatedly replace the originally heavier side by the augmented lighter side. In a tie choose either nonempty side to remove. No removed type is replenished, so one disappears. No new type is introduced, $W$ is unchanged and $d$ cannot increase. This contradicts minimality. Thus $2^{m-1}\le e<4A$, giving $s(C,A)<a+4$. This proves the upper half of Theorem~8.

\subsection{Two examples requiring six weights}

The key to the lower bound is to compare all light weights before choosing their prices. Fix a reference weight $e$ and an even capacity $C$. Write $r_w=C\bmod w$, $r=r_e$ and $U=2e-r$. A residual packing of total weight $W$ and maximum weight $d$ has profit at most the sum $Y'$ of its pure prices, counting every copy. Put
\begin{equation}
Y'=\sum_w\frac{w}{C-r_w},\qquad
Y_0=\frac{R-e}{C-r},\qquad E=C(C-r)(Y_0-Y').
\end{equation}

Small $E$ favors a packing. For $d\ne e$, suppose that $2d-r_w\ge U+1$ for every used weight. At a weight $j$ of largest remainder we obtain
\begin{equation}
Y'\le\frac{R-d}{C-r_j}
=\frac12-\frac{2d+2-r_j}{2(C-r_j)}\le\frac12-\frac{U+3}{2C}.
\end{equation}

Indeed $R=C/2-1$. Subtracting from $Y_0=1/2-(U+2)/(2(C-r))$ gives
\begin{equation}
E\ge\frac{C-(U+3)r}{2}.
\end{equation}

For $d=e$, subtraction instead gives
\begin{equation}
E=C(R-e-W)+\sum_w\frac{Cw(r-r_w)}{C-r_w}.
\end{equation}

\textbf{A 24-bit capacity.} Take $A=119$, $C=10\,348\,440$ and $e=127$. Then $R=5\,174\,219$, $r=99$ and $U=155$. Table~\ref{tab:5} gives the eight offsets $h=e-w$ and integer costs $P_h=w(r-r_w)$.

\begin{table}[!htb]
\centering\small
\caption{Remainders and integer costs for $e=127$.}\label{tab:5}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$h$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ \\
\midrule
$r_w$ & $60$ & $65$ & $20$ & $81$ & $34$ & $36$ & $0$ & $81$ \\
$P_h$ & $4914$ & $4250$ & $9796$ & $2214$ & $7930$ & $7623$ & $11880$ & $2142$ \\
\bottomrule
\end{tabular}
\end{table}

For $128$ through $154$, the minima of $2w-r_w$ on successive blocks of seven, with six in the last block, are $157,180,164,174$. Above that range $2w-r_w\ge w+1$. Together with the table this gives the required test for $d\ne e$, including $w=e$ since then $d>e$. Its cost exceeds five million.

With $d=e$, every offset costs $K_h=CP_h/(C-r_w)\in[P_h,P_h+1)$ and each copy of $e$ costs zero. Slack costs at least $C$. For an exact fill of $R-e$ the offsets must sum to $15$ modulo $127$. A sum of $142$ or more costs at least $142\cdot250$, since $P_h\ge250h$. Thus it suffices to make $15$.

Replace any $3,5,6,7$ by its binary expansion and carry any equal powers of two in pairs. Each operation saves at least $502$ in integer cost, with equality only for expanding $7$. The unique minimum is $8+4+2+1$, costing $13520$ before rounding. The unique runner-up is $8+7$, costing $14022$. Every other expansion or carry saves at least $632$. Rounding changes any sum by less than fifteen, so these rankings persist. With only one offset the best choice is $5+5+5$, as comparison with fifteen ones and five threes shows. Its cost is less than $23793$.

All these fillings exist. For example the first uses $40737$ copies of $127$ in the residual packing. The pure prices are compatible since $r_w<119$. Complete each filling with another $127$ and the heavy item $(5\,174\,221,1-1/81483)$. Every competitor with a heavy item and a nonempty residual packing is covered by these comparisons. An empty residual packing earns at most one, and step 1 of Theorem 6 bounds any packing without a heavy item by a two-type example with one. Thus $s(C,A)=6$. In the notation of Section 7,
\begin{equation}
\Gamma_4=\Gamma_5,\qquad
\Gamma-\Gamma_5=\frac{K_7-K_4-K_2-K_1}{C(C-r)}
\approx 4.6870\cdot10^{-12}.
\end{equation}

The last improvement is easy to miss in a floating-point search. These examples also explain why an argument about a single packing is insufficient. The bounds must hold across all menus.

\textbf{From a small example to a general construction.} Take $A=269$ and a reference weight $e=293$. The purpose of the four lighter weights in Table~\ref{tab:6} is to make a prescribed difference of $62$ from a multiple of $293$. The last column is an integer cost used to compare ways of making that difference.

\begin{table}[!htb]
\centering\small
\caption{Four lighter weights for the construction at $A=269$.}\label{tab:6}
\begin{tabular}{@{}lccccc@{}}
\toprule
Weight $w_i$ & Offset $h_i$ & $\nu_2(h_i)$ & $t_i$ & $C\bmod w_i$ & $P_i=w_i t_i$ \\
\midrule
$283$ & $10$ & $1$ & $29$ & $142$ & $8207$ \\
$281$ & $12$ & $2$ & $30$ & $141$ & $8430$ \\
$269$ & $24$ & $3$ & $55$ & $116$ & $14795$ \\
$277$ & $16$ & $4$ & $35$ & $136$ & $9695$ \\
\bottomrule
\end{tabular}
\end{table}

Here $\nu_2(h)$ is the exponent of two in the positive integer $h$. Put $D=10+12+24+16=62$, $r=293-2D+2=171$ and $U=2\cdot293-r=415$. Take the least even $C>4\cdot293^3$ with the displayed remainders, remainder $171$ at $293$, and remainder zero at every other integer from $269$ to $415$. This uniquely specifies a 510-bit integer. The five exceptional moduli are primes with no other multiple in the interval. The Chinese remainder theorem thus applies after combining the zero congruences.

Because $R=C/2-1\equiv231\equiv-62\pmod{293}$, the four weights in the table, one of each, and copies of $293$ fill $R-293$ exactly. The offset can also be made as $10+3\cdot12+16$. The respective integer costs are $41127$ and $43192$, the two lowest at offset $62$. The exact cost of the first packing is below $41127+293=41420$, whereas an unlisted light weight below $293$ costs at least $269\cdot171=45999$. Section 6.4 derives these costs and shows why no different maximum light weight can help. The sixth weight is $C-R$. The number of copies of $293$ in the residual packing is $(R-293-1110)/293$, before adding one companion. This example uses the numerical inequalities in Section 6.4 directly, independently of the asymptotic prime selection lemma.

\subsection{Choosing closely spaced prime weights}

Write $\nu_2(h)$ for the exponent of two in a positive integer $h$. Only the sum of the offsets from a common weight needs to be small. Imposing the same very short distance on every offset would discard useful choices.

\textbf{Lemma 8.1.} There are absolute positive integers $J,A_0$ such that for every $A\ge A_0$, with $\ell=\lfloor\log_2(A/a)\rfloor$, at least half the primes $e$ in $[A,3A/2]$ admit $k=\ell-4J$ primes $w_i$ in $[A,e)$ such that the offsets $h_i=e-w_i$ have distinct $\nu_2(h_i)$ and $\sum_i h_i\le A/100$.

\textbf{A uniform count of prime pairs.} For even $2\le t\le A$ the number of pairs of primes $p,p+t$ in this interval is
\begin{equation}
O\left(\frac{A}{a^2}\frac{t}{\varphi(t)}\right),
\end{equation}
where $\varphi$ is Euler's totient. We include the uniformity argument because the shifts will depend on $A$. Apply the Selberg upper bound sieve~\cite[Theorem 30]{Tao2015} to the integers in the interval. At each prime $p\le u$ exclude the classes $0,-t$ modulo $p$, numbering $\nu(p)=1$ if $p$ divides $t$ and two otherwise. In particular $\nu(2)=1$. Put $L=A^{1/12}$ and $u=L^{1/10}$. On squarefree products of the sieving primes extend $\nu$ and $h(p)=\nu(p)/(p-\nu(p))$ multiplicatively. For simultaneous membership in the excluded classes at all primes dividing $d$, the counting error is $O(\nu(d))$ by the Chinese remainder theorem. The sieve gives the upper bound
\begin{equation}
O\left(\frac A{\sum_{d\le L} h(d)}
   +\sum_{d\le L^2}\tau_3(d)\nu(d)\right)
\end{equation}
over these products, where $\tau_3(d)$ counts ordered factorizations into three factors. The error is $O(L^8)$ since $\tau_3(d)\nu(d)\le d^3$. Under weights proportional to $h(d)$ on all products, the mean of $\ln d$ is $\sum_{p\le u}\nu(p)\ln(p)/p\le(2+o(1))\ln u$ by the prime number theorem and partial summation. Since $\ln L=10\ln u$, at least half the mass lies below $L$. Furthermore,
\begin{equation}
\sum_d h(d)=\prod_{p\le u}(1-\nu(p)/p)^{-1}
\ge\frac{\varphi(t)}{t}\prod_{p\le u}(1-1/p)^{-2}
\ge\frac{\varphi(t)}t\left(\sum_{n\le u}1/n\right)^2.
\end{equation}

The middle comparison holds prime by prime. These estimates prove the uniform count. For the next step we also need the bound $\sum_{b\le X}b/\varphi(b)=O(X)$. To see this, write $b/\varphi(b)$ as the sum of $1/\varphi(d)$ over all squarefree divisors $d$ of $b$ and use $\prod_p(1+1/(p(p-1)))<\infty$.

\textbf{Proof of Lemma 8.1.} There are $\Theta(A/a)$ candidate primes by the prime number theorem. For each integer $j\ge J$ with $k_j=\ell-4j>0$, split $[A,2A)$ into $2^j$ half-open windows of equal length, each subdivided into $2^{2j}$ equal blocks. Work only with the candidate primes in $[A,3A/2]$. We bound the number of primes $e$ which lack $k_j$ distinct valuations witnessed by earlier primes in the same window. Put $M=2^{\ell-2j}$.

First, there are at most $2^j M$ first occurrences of a residue modulo $M$ in a window. Second, any prime repeating a residue already seen inside its current block belongs to a pair with difference $bM$ for some positive $b\le A/(2^{3j}M)$. Since $bM/\varphi(bM)\le2b/\varphi(b)$, the count of such primes is at most
\begin{equation}
O\left(\frac A{a^2}\frac{A}{2^{3j}M}\right)
=O\left(\frac A a\,2^{-j}\right).
\end{equation}

If the range of $b$ is empty this count is zero. We used $2^\ell>A/(2a)$ in the last estimate. Both exclusions are for counting only. All earlier primes remain available as witnesses.

Within each block the primes still to be considered have distinct residues, each occurring in a preceding block of the same window. Form the binary tree of all residues in those preceding blocks, reading their $\ell-2j$ bits from least to most significant. At most $2^{k_j}$ leaves have fewer than $k_j$ branching ancestors, as is seen by contracting paths with one child. Thus at most $2^{3j}2^{k_j}$ further primes fail across all blocks. For a remaining prime $e$, at each branching ancestor of its leaf choose an earlier prime in the opposite child. Its first differing bit is precisely the valuation of its positive difference from $e$. All these differences are at most $A/2^j$.

Both $2^j M$ and $2^{3j}2^{k_j}$ equal $2^{\ell-j}$. The union of all exceptions therefore has size $O((A/a)2^{-J})$, with an absolute constant. Fix $J$ large enough to retain at least half the primes and to have $8\cdot2^{-J}\le1/100$. For any retained $e$, keep the shortest difference for each valuation and take the $k_J$ shortest among them. In increasing order the difference of rank $k_j$ is at most $A/2^j$. The ranks from $\max(0,k_j-4)+1$ through $k_j$ thus cost at most $4A/2^j$ in total. Summing over the scales proves the lemma.

\subsection{Making every selected weight necessary}

Order the offsets in Lemma 8.1 by strictly increasing $\nu_2(h_i)$. Set
\begin{equation}
D=\sum_i h_i,\quad r=e-2D+2,\quad U=2e-r,\quad
b_i=2^{k-i},\quad t_i=\lceil e(2h_i+b_i)/w_i\rceil,\quad P_i=w_i t_i .
\end{equation}

We record the inequalities needed below. Since $k\ge2$ and the offsets are positive even integers, $2D-2>\max_i h_i$ and hence $r<\min_i w_i$. Also $r\ge0.98A$, $U\le1.52A<2A$ and $2^k=O(A/a)=o(A)$. Rounding up gives $2h_i+b_i\le P_i/e<2h_i+b_i+1$. Consequently, for all sufficiently large $A$,
\begin{equation}
\sum_i P_i+e<e(2D+2^k+k+1)<Ar<e^2.
\end{equation}

In particular $0<t_i<r$ and $t_i>2h_i$.

Choose an even $C>4e^3$ with remainders $r_j=C\bmod j$ for $A\le j\le U$ prescribed by
\begin{equation}
r_e=r,\qquad r_{w_i}=r-t_i,\qquad r_j=0\quad\text{at all other weights in this interval}.
\end{equation}

No selected prime has another multiple in this interval. Combine the unselected moduli and two by their least common multiple, then apply the Chinese remainder theorem with the distinct odd selected primes. This yields an infinite progression. The first solution above the threshold has $\log C=O(A)$ since the logarithm of the least common multiple through $2A$ is $O(A)$ by the prime number theorem.

\textbf{A comparison for every menu.} Use the cost $E$ from Section 6.2. In every residual packing with $d\ne e$, each used $j$ satisfies $2d-r_j\ge U+1$. For $j=w_i$ use $t_i>2h_i$. For $j=e$ use $d>e$. At other weights use $2A>U$ or $j>U$. Hence $E\ge(C-(U+3)r)/2>e^2$. When $d=e$ use the exact difference formula there.

\textbf{Forcing the total offset.} Since $e$ is odd and $2R=C-2\equiv-2D\pmod e$, one has $R\equiv-D\pmod e$. Take one copy of each $w_i$ and fill $R-e$ exactly with additional copies of $e$. There is room for at least one such copy by $C>4e^3$ and $k=O(\log A)$. Let $Y_*$ be the bound $Y'$ for this packing. The copies of $e$ cost zero. Each $w_i$ costs an amount in $[P_i,P_i+1)$ because $P_i<e^2$, $r_{w_i}<e$ and $P_i r_{w_i}<C-r_{w_i}$. Thus the proposed cost is less than $\sum_i P_i+e<Ar$.

Any packing matching or beating this bound must have $d=e$. One unit of slack costs $C$ and an unselected weight costs at least $Ar$. Hence only selected weights occur and $W=R-e$. Their multiplicities $x_i$ at $w_i$ satisfy $\sum_i x_i h_i\equiv D\pmod e$. The sum is nonnegative and $0<D<e$. A sum of at least $D+e$ costs more than $2e^2$ by $P_i\ge2eh_i$. Therefore $\sum_i x_i h_i=D$.

\textbf{Forcing the multiplicities.} At the first $i$ with $x_i\ne1$, reduction modulo $2^{1+\nu_2(h_i)}$ cancels all later terms. Thus $x_i$ is odd and at least three. Subtract $2eD$ from the integer costs and divide by $e$. Each adjusted unit cost lies in $[b_i,b_i+1)$. Even if all later items are omitted, the increase is at least
\begin{equation}
2b_i-\sum_{j>i}(b_j+1)=2^{k-i}+1-(k-i)\ge2.
\end{equation}

In the original units this costs at least $2e$ more, exceeding the total rounding error of less than $e$ in the proposed packing. Hence the maximum pure-copy bound forces $x_i=1$ for all $i$.

\textbf{Transferring the bound to every extremizer.} The light prices $v_w=w/(C-r_w)$ are simultaneously feasible because each selected remainder is at most $r<\min_i w_i$. Moreover
\begin{equation}
v_{w_i}=\frac{w_i}{C-r+t_i}<\frac{e}{C-r}=v_e .
\end{equation}

Add $(C-R,1-v_e)$ and reserve a companion of weight $e$. This menu attains $1+Y_*$. For any maximizing packing containing a heavy item, its normalized profit $Z$ therefore satisfies
\begin{equation}
1+Y_*\le Z\le 1+Y'\le1+Y_* .
\end{equation}

All inequalities are equalities. We have $d=e$, $W=R-e$ and exactly one copy of each $w_i$ among the survivors. The two deleted items weigh at least $C-R$ and $e$, respectively. The capacity forces both lower bounds to be tight. A tie without a heavy item would, by step 1 of Theorem 6, yield a two-type maximizer with a heavy item, which we have just ruled out. Hence $s(C,A)=k+2$ on the entire progression. This proves Theorem 8.

\subsection{Capacity required for a large support}\label{sec:capacity}

For $1\le k\le s(A)$ let
\[
 T_k(A)=\min\{C\ge A:s(C,A)\ge k\},\qquad C_*(A)=T_{s(A)}(A).
\]
All capacities and weights are integers. The definition requires only the first occurrence and imposes no monotonicity in $C$. The following bound applies even to supports within a logarithmic term of the maximum.

\textbf{Theorem 9.} Let $a=\log_2 A$, fix $0<\kappa<1/2$ and take any absolute constant $\gamma>0$ valid in Suzuki's Lemma~3~\cite{Suzuki2018}. For real $b\ge2$ put
\begin{equation}\label{eq:saving}
 \delta=\max\left\{\frac{1}{16\cdot2^{\lceil b\rceil}},
  \min\left\{\frac1{64},\frac{\kappa\gamma}{(b+1)^2}\right\}\right\}.
\end{equation}
As $A\to\infty$, uniformly in $b\ge2$ and $A\le C\le A^b$,
\begin{equation}\label{eq:poly}
 s(C,A)\le (1-\delta)a+\tfrac12\log_2 a+O(1).
\end{equation}
In particular
\begin{equation}\label{eq:first}
 \liminf_{A\to\infty}\frac{\log_A C_*(A)}{\sqrt{a/\log_2 a}}\ge\sqrt{\gamma/3}.
\end{equation}
More generally, if $1\le k(A)\le s(A)$ and $k(A)\ge a-\sigma\log_2 a-O(1)$ for a fixed $\sigma\ge1$, the same lower limit with $T_{k(A)}(A)$ in place of $C_*(A)$ is at least $\sqrt{\gamma/(2\sigma+1)}$.

The first term of~\eqref{eq:saving} gives an explicit saving at every fixed $b$. The second has order $b^{-2}$ as $b$ grows. We use only the existence of $\gamma$ and give no numerical crossover. The implied constants in~\eqref{eq:poly} may depend on $\kappa$ and $\gamma$.

\textbf{Proof.} By Theorem~8 it suffices to consider
\begin{equation}\label{eq:active}
 C>A^{3/2},\qquad \delta a>\tfrac12\log_2 a .
\end{equation}
Indeed, $s(C,A)\le3$ in the small-capacity range, and $s(A)\le a+O(1)$ suffices when the second inequality fails. Put $N=\lfloor A^{1-\delta}\rfloor$. Then $N/A\le A^{-\delta}<a^{-1/2}$ uniformly. Let $\{x\}$ denote fractional part.

\textbf{Counting useful remainders.} Set $\rho=\min\{1/4,(1/\kappa-2)/4\}>0$. We will show that
\begin{equation}\label{eq:hits}
 \#\left\{z\in\mathbb Z:A+N<z\le A+2N,\ 
       1-\frac{4N}{A}<\{C/z\}<1-\frac{3N}{A}\right\}
 =\frac{N^2}{A}\left(1+O(A^{-\rho\delta})\right).
\end{equation}
The relative error tends to zero by~\eqref{eq:active}. We give two estimates for the same exponential sum and then a common counting argument.

Write $P=A+N$, $P'=A+2N$, $H_0=\lceil A^{3\delta}\rceil$ and $\mathrm e(t)=\exp(2\pi\mathrm i t)$. For integers $1\le h<H_0$ we claim
\begin{equation}\label{eq:frequency}
 \left|\frac1N\sum_{P<n\le P'}\mathrm e(hC/n)\right|
 \ll A^{-(1+4\rho)\delta}.
\end{equation}
The same estimate for negative frequencies follows by conjugation.

\emph{Reciprocal sums.} Suppose the second term gives the maximum in~\eqref{eq:saving}. For $X=hC$ we have $4\le P<P'\le2P$ and $4\le A^{3/2}<X<A^{b+1}$, since $h<A^{3\delta}$ and $\delta\le1/64$. By~\cite[Lemma 3]{Suzuki2018},
\[
 \left|\sum_{P<n\le P'}\mathrm e(X/n)\right|
 \ll P\exp\left(-\gamma\frac{(\ln P)^3}{(\ln X)^2}\right)+P^2/X .
\]
Dividing by the interval length costs a factor $P/N\ll A^\delta$. The resulting bound is
\[
 \ll A^\delta\left(A^{-\gamma/(b+1)^2}+A^{-1/2}\right)
 \ll A^{-(1+4\rho)\delta},
\]
since $\gamma/(b+1)^2\ge\delta/\kappa\ge(2+4\rho)\delta$ and $(2+4\rho)\delta\le3/64$.

\emph{An explicit alternative.} Suppose $\delta=1/(16\cdot 2^{\lceil b\rceil})$. Now~\eqref{eq:active} implies $b=O(\log a)$. Put $j=\lfloor\log_A C+1/2\rfloor$, $D=2^j$ and $\lambda=j!\,h C/(P')^{j+1}$. Then $2\le j\le\lceil b\rceil$ and $A^{-3/2}\le C/A^{j+1}\le A^{-1/2}$. On this interval the $j$th derivative of $(-1)^j hC/x$ lies between $\lambda$ and $2\lambda$, with
\[
 \tfrac12 A^{-3/2}\le\lambda\le A^{-2/5}.
\]
Indeed $(1+2N/A)^{j+1}=1+o(1)$, $j!=A^{o(1)}$ and $h<A^{3/64}$. The classical derivative estimate in~\cite[Eq. (1)]{HeathBrown2017}, with an implied constant independent of $j$, bounds the left side of~\eqref{eq:frequency} by
\[
 \ll\lambda^{1/(D-2)}+N^{-4/D}\lambda^{-1/(D-2)}
 \ll A^{-2/(5D)}+A^{-(1-4\delta)/D}\ll A^{-5\delta}.
\]
Here $D/(D-2)\le2$ and $D\le 2^{\lceil b\rceil}$. This proves~\eqref{eq:frequency} in both cases.

\textbf{From sums to a count.} Centre the target arc on the unit circle at $\theta=1-7N/(2A)$. Its half-width is $w=N/(2A)$. Put $u=wA^{-\rho\delta}$, and let $I_v$ indicate the open arc of radius $v$ about zero. For large $A$, $0<u<w$ and $w+2u<1/2$. Using convolution with respect to normalized length, set
\[
 F_\pm= I_{w\pm u}*\frac{I_u}{2u}.
\]
Averaging over a radius $u$ gives $F_-\le I_w\le F_+$, including at the endpoints. The means are $2(w\pm u)$. Integration of the two factors yields
$|\widehat F_\pm(h)|\ll\min\{w,1/(uh^2)\}$ for $h\ne0$.
The Fourier series converge absolutely and represent the continuous convolutions everywhere, for instance by Fej\'er summation.

Average $F_\pm(C/n-\theta)$ over $P<n\le P'$. Splitting at $1/u$ gives total absolute coefficient mass $O(w/u)$ for $0<|h|<H_0$. For $|h|\ge H_0$ the mass is $O(1/(uH_0))$. By~\eqref{eq:frequency}, both averages are
\[
 2w+O\left(u+(w/u)A^{-(1+4\rho)\delta}+\frac1{uH_0}\right)
 =2w+O(wA^{-\rho\delta}).
\]
Indeed $w\asymp A^{-\delta}$ and $1/(uH_0)\ll A^{-(2-\rho)\delta}$. The two bounds on $I_w$ now give~\eqref{eq:hits} after multiplication by $N$.

\textbf{From one weight to a short interval.} Use $R=\lfloor(C-1)/2\rfloor$ and the residual packing of Section~6.1, with profit $Y=\Gamma(C,A)-1$, largest weight $d$ and minimum support size $m$. We prove a deterministic implication for \emph{any} positive integer $N$ and any $z$ counted on the left of~\eqref{eq:hits}.
\begin{equation}\label{eq:compress}
 4N<A,\qquad CN^2\ge4A^3 \qquad\Longrightarrow\qquad d<A+16N .
\end{equation}
These hypotheses hold uniformly in~\eqref{eq:active}, since $CN^2/A^3\gg A^{1/2-2\delta}$. Writing $r=C\bmod z$, the open arc gives
\[
 A-4N<z(1-4N/A)<r<z(1-3N/A)
 \le(A+2N)(1-3N/A)<A.
\]
Give $A$ and $z$ their pure prices $p=1/\lfloor C/A\rfloor$ and $q=z/(C-r)=1/\lfloor C/z\rfloor$. Both remainders are below $A$, and $0<p\le q<1$.

Start with $t=\lfloor R/z\rfloor+1$ copies of $z$. Replace $\ell=\lceil(tz-R)/(z-A)\rceil$ of them by $A$. We need \emph{two} copies of $z$ left, one as companion and one in the residual packing. With $x=A/N>4$, the inequality $C/A\ge4x^2$ gives
\[
 1\le \ell\le\left\lceil\frac{z}{z-A}\right\rceil\le x+2,\qquad
 t>R/z\ge(C-2)/(3A)>x+4.
\]
Here $(4x^2-2)/3>x+4$. The slack $h=R-tz+\ell(z-A)$ lies in $[0,z-A)\subseteq[0,2N)$. Reserve one $z$ and add a heavy item of weight $C-R$ with profit $1-q$. The heavy primary admits $z$ as its best extra item. Neither light primary admits any extra item. Thus the score is one and the two reserved items earn one together.

Thus $Y\ge\ell p+(t-\ell-1)q$. Since $Cp\ge A$ and $(C-r)q=z$,
\[
 C(C-r)Y\ge C(R-h-z)-\ell Ar .
\]
Combine this with $2CY<C-d$ from~\eqref{eq:pure} to get
\[
 d(C-r)<C(C-2R+2z+2h-r)+2\ell Ar\le C(A+14N)+2\ell Ar.
\]
We used $C-2R\le2$, $z\le A+2N$, $h<2N$ and $r>A-4N$. Finally $\ell N\le A+2N$ gives
\[
 rN(A+16N+2\ell A)\le A(5AN+3A^2)\le 8A^3\le2CN^2 .
\]
It follows that $d(C-r)<(A+16N)(C-r)$, proving~\eqref{eq:compress}.

\textbf{Why the size condition matters.} For a specified $z$ in a finite window, retaining two copies in this replacement is possible exactly when $tz-R\le(t-2)(z-A)$. Take $A=64$, $N=4$ and $z=72$. Both $920$ and $992$ leave remainder $56$ modulo $72$ and both give $t=7$. At most five substitutions can be made while retaining two copies, saving $40$ units. The initial excesses are $45$ and $9$, respectively. The first capacity leaves one copy after the minimum number of substitutions, the second leaves five. Neither satisfies $CN^2\ge4A^3$.

\textbf{Counting types.} For sufficiently large $A$, the argument in Section~6.1 gives a weight $e$ occurring at least $4m$ times. Subtract $e$ from each of the other $m-1$ distinct weights. The subset sums retain their distinct residues modulo $e$, so they are distinct integers. Each signed summand has magnitude at most $d-A$. For $m\ge2$ include each independently with probability $1/2$. The variance is at most $m(d-A)^2/4$, so at least half the sums are within $(d-A)\sqrt m$ of their mean. Counting integers and using~\eqref{eq:compress} gives
\begin{equation}\label{eq:spread}
 2^{m-2}\le1+2(d-A)\sqrt m\le1+32N\sqrt m.
\end{equation}
The bound holds directly for $m=1$. As $m=O(a)$ and $s(C,A)\le m+1$, taking logarithms proves~\eqref{eq:poly}.

\textbf{First occurrence.} Fix $0<\lambda<\sqrt{\kappa\gamma/(\sigma+1/2)}$ and set $b=\lambda\sqrt{a/\log_2 a}$. Then $\delta a/\log_2 a\to\kappa\gamma/\lambda^2>\sigma+1/2$. By~\eqref{eq:poly}, for some $\xi>0$ every $C\le A^b$ with $C\ge A$ satisfies
\[
 s(C,A)\le a-(\sigma+\xi)\log_2 a+O(1)<k(A)
\]
for large $A$. Thus $T_{k(A)}(A)>A^b$. Take the lower limit first, then let $\lambda$ tend to its upper endpoint and $\kappa$ to $1/2$. This gives $\sqrt{\gamma/(2\sigma+1)}$. Theorem~8 allows $k(A)=s(A)$ and $\sigma=1$, proving~\eqref{eq:first}.

\subsection{A sharper bound up to quadratic capacity}

For $C$ of order $A^2$ the slope of $C/x$ near $A$ is of constant order. A uniform estimate for each frequency loses information about how often a multiple of this slope can be close to an integer. Keeping track of these frequencies gives a stronger bound.

\textbf{Proposition 9.1.} Write $Q=C/A$. Uniformly as $Q\to\infty$,
\begin{equation}\label{eq:Qsize}
 s(C,A)\le\log_2 Q+\tfrac12\log_2\log_2 Q+O(1).
\end{equation}
For $C>A^{3/2}$ and sufficiently large $A$, the largest residual weight in Section~6.1 satisfies
\begin{equation}\label{eq:localwidth}
 d-A\ll\min\{Q,\max\{C^{1/3},\sqrt{A^3/C}\}\}.
\end{equation}
Consequently, for each fixed $L>0$, uniformly for $A\le C\le L A^2$,
\begin{equation}\label{eq:quadratic}
 s(C,A)\le\tfrac23a+\tfrac12\log_2 a+O_L(1).
\end{equation}

\textbf{Proof.} First $d-A=O(Q)$ for $Q>\sqrt A$. If $Q\ge A/16$, use $d<4A$. Otherwise take the largest odd $q\le Q-1-2Q^2/A$. Then $q>7Q/8-3>Q/2$ for large $Q$. Put $z=\lfloor(C-A)/q\rfloor+1$. Since $q(A+2Q)<C-A$, we have $z>A+2Q$ and $0<A-q\le C-qz<A$. Thus $(q-1)z+2A<C$. At the pure prices take $(q-1)/2$ copies of $z$ and one $A$, reserving one $z$ as companion. This gives
\[
 \frac{q-3}{2q}+\frac1Q\le Y<\frac12-\frac d{2C},
 \qquad d-A<\frac{3A(Q-q)}q<30Q ,
\]
where $Q-q<3+2Q^2/A$ and $A<Q^2$. The first inequality of~\eqref{eq:spread} now gives $2^{m-2}\ll1+Q\sqrt m$. Taking logarithms first gives $m=O(\log Q)$, then~\eqref{eq:Qsize}. For $Q\le\sqrt A$ use Theorem~8. Bounded $A$ causes no difficulty by $d<4A$.

\textbf{Locating a weight.} Put $M_0=\max\{C^{1/3},\sqrt{A^3/C}\}$ and $N=\lceil K M_0\rceil$, for an absolute constant $K\ge2$ to be chosen. As before, $P=A+N$, $P'=A+2N$, $w=N/(2A)$ and $\theta=1-7w$. If $w>1/32$ then $A\ll K M_0$ and the trivial bound on $d$ suffices. Otherwise $4N<A$ and $CN^2\ge4A^3$. We seek a single hit in the open arc of radius $w$ about $\theta$.

Take the triangular function $F=I_{w/2}*I_{w/2}/w$. It is nonnegative, vanishes outside the open arc of radius $w$ about zero and has mean $w$. Its nonzero Fourier coefficients divided by $w$ are $(\sin(\pi h w)/(\pi h w))^2$. Write $t=C/A^2$ and set
\[
 B_h=\min\{1,(hw)^{-2}\},\qquad S_h=\sum_{P<n\le P'}\mathrm e(hC/n).
\]
Absolute convergence gives
\begin{equation}\label{eq:mean}
 \left|\frac{1}{Nw}\sum_{P<n\le P'} F(C/n-\theta)-1\right|
 \ll\sum_{h\ge1} B_h\,\frac{|S_h|}{N}.
\end{equation}

\textbf{Frequencies away from an integer slope.} Call $h$ resonant if
$\operatorname{dist}(ht,\mathbb Z)\le8wht+t/2$.
For $f(x)=hC/x$ we have $ht(1-8w)\le |f'(x)|\le ht$ on $[P,P']$. For a nonresonant $h$ the consecutive differences $y_n=f(n+1)-f(n)$ are monotone in a single interval between consecutive integers, at distance at least $t/2$ from either endpoint. Hence $|S_h|\ll1/t$. Indeed, write $\mathrm e(f(n))=(\mathrm e(f(n+1))-\mathrm e(f(n)))/(\mathrm e(y_n)-1)$ up to the penultimate term. The reciprocal has constant real part and monotone imaginary part, with magnitude $O(1/t)$, so summation by parts gives the bound. These frequencies contribute $O(1/(Nwt))=O(A^3/(CN^2))$ to~\eqref{eq:mean}.

\textbf{Resonant frequencies.} Choose a nearest integer $r$ to $ht$, breaking ties arbitrarily. Since $8w\le1/4$ and $t/2\le ht/2$, we have $ht/4\le r\le7ht/4$ and $r\ge1$. At a given $r$, the possible $h$ lie in
\[
 \left[\frac{r-t/2}{t(1+8w)},\frac{r+t/2}{t(1-8w)}\right].
\]
Its length is $(1+16rw/t)/(1-64w^2)$, giving $O(1+rw/t)$ choices. The second derivative of $f$ ranges from $2hC/(P')^3\asymp ht/A$ to at most $(18/17)^3<2$ times this value. The estimate in~\cite[Eq. (1)]{HeathBrown2017} with order two gives
\[
 \frac{|S_h|}{N}\ll\sqrt{\frac{ht}A}+\frac1N\sqrt{\frac{A}{ht}} .
\]
The first term, summed with weights $B_h$ even over all $h$, costs $O(\sqrt{t/A}\,w^{-3/2})=O(\sqrt C/N^{3/2})$. For the second put $D=t/w$. Grouping by $r$ bounds its contribution by a constant times
\[
 \frac{\sqrt A}{N}\sum_{r\ge1}r^{-1/2}(1+r/D)\min\{1,(D/r)^2\}
 \ll \frac{\sqrt{AD}}{N}\ll\frac{\sqrt C}{N^{3/2}} .
\]
For $D\ge1$ split the sum at $D$ and bound the tail by summing $D^2r^{-5/2}+Dr^{-3/2}$. For $D<1$ the whole sum is $O(D)$.

The right side of~\eqref{eq:mean} is therefore $O(K^{-2}+K^{-3/2})$. Choose $K$ so the left side is less than one. The average is positive, giving a hit strictly inside the arc. Apply~\eqref{eq:compress} to obtain~\eqref{eq:localwidth}.

Finally split at $C=A^{5/3}$. Below this point $Q\le A^{2/3}$, so use~\eqref{eq:Qsize} or Theorem~8. Above it and up to $L A^2$, we have $M_0\le\max\{1,L^{1/3}\}A^{2/3}$. Now~\eqref{eq:spread} and $m=O(a)$ prove~\eqref{eq:quadratic}.

\section{How many weights suffice at a given accuracy?}

Write $\Gamma_j(C,A)$ for the maximum ratio using at most $j$ distinct weights and put $\Delta_j=\Gamma-\Gamma_j$. These maxima exist by normalization and finiteness of the choices of weights. For additive error $\varepsilon\ge0$ in the ratio $Z/H$, define
\begin{equation}
s_\varepsilon(C,A)=\min\{j:\Delta_j(C,A)\le\varepsilon\},\qquad
s_\varepsilon(A)=\max_{C\ge A}s_\varepsilon(C,A).
\end{equation}

Thus $s_0(A)=s(A)$. In the example at capacity $720$, the exact two-weight value is $13/9$ by the formula below. The three- and four-weight values coincide at $35/24$. Thus the minimum drops directly from five to three at $\varepsilon=1/2907$, then to two at $331/23256$, and to one at $10667/23256$. At $(C,A)=(562,37)$ the three-weight loss is $3947/2730-263/182=1/1365$. Thus the same tolerance $1/2907$ requires four weights there. This explains why taking the maximum over capacities matters. Here the allowable weights and their profits can all change. A support restriction on packings in a given menu~\cite{Chirkov2006} and sparse approximation of a target using fixed generators~\cite{Kuhlmann2026} have different objectives.

\textbf{Computing the entire trade-off.} One type gives ratio one. For $C>4A$ and $j\ge2$, impose $|T|\le j-1$ in Theorem 6 to obtain $\Gamma_j$. Step 1 uses two types. After deleting a heavy item, the residual support has at most $j-1$ types. Completion needs only one new type since the companion is a copy of a residual type. Exchanges and price changes introduce no types, and the comparison with a singleton in step 3 remains available. Thus one may enumerate the sets once, keeping the best value for each size limit. At $C\le4A$ the examples in Theorem 5 use at most two types except at $(12,3)$. There the triple $5+4+3$ cannot beat $H$ with two types, because at least two of the three envelope values coincide. Figure~\ref{fig:thresholds} illustrates two cases where one extra type gives no gain, but two do.

\begin{figure}[!htb]
\centering\setlength{\unitlength}{1pt}\footnotesize
\begin{picture}(409,123)
\put(100.000,115.000){\makebox(0,0){$(C,A)=(720,37)$}}
\linethickness{0.3pt}
\put(17.000,25.000){\line(1,0){175}}
\put(17.000,25.000){\line(0,1){73}}
\put(10.000,28.000){\makebox(0,0){$1$}}
\put(15.000,28.000){\line(1,0){2}}
\put(10.000,41.000){\makebox(0,0){$2$}}
\put(15.000,41.000){\line(1,0){2}}
\put(10.000,54.000){\makebox(0,0){$3$}}
\put(15.000,54.000){\line(1,0){2}}
\put(10.000,67.000){\makebox(0,0){$4$}}
\put(15.000,67.000){\line(1,0){2}}
\put(10.000,80.000){\makebox(0,0){$5$}}
\put(15.000,80.000){\line(1,0){2}}
\put(10.000,93.000){\makebox(0,0){$6$}}
\put(15.000,93.000){\line(1,0){2}}
\put(192.000,25.000){\line(0,-1){3}}
\put(192.000,15.000){\makebox(0,0){$1$}}
\put(148.250,25.000){\line(0,-1){3}}
\put(148.250,15.000){\makebox(0,0){$10^{-1}$}}
\put(104.500,25.000){\line(0,-1){3}}
\put(104.500,15.000){\makebox(0,0){$10^{-2}$}}
\put(60.750,25.000){\line(0,-1){3}}
\put(60.750,15.000){\makebox(0,0){$10^{-3}$}}
\put(17.000,25.000){\line(0,-1){3}}
\put(17.000,15.000){\makebox(0,0){$10^{-4}$}}
\put(105.000,3.000){\makebox(0,0){Additive error $\varepsilon$}}
\linethickness{1pt}
\put(17.000,80.000){\line(1,0){21.274}}
\linethickness{0.5pt}
\put(40.474,80.000){\circle{4.4}}
\put(40.474,58.000){\line(0,1){1.15}}
\put(40.474,61.000){\line(0,1){1.15}}
\put(40.474,64.000){\line(0,1){1.15}}
\put(40.474,67.000){\line(0,1){1.15}}
\put(40.474,70.000){\line(0,1){1.15}}
\put(40.474,73.000){\line(0,1){1.15}}
\put(40.474,76.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(40.474,54.000){\line(1,0){68.532}}
\put(40.474,54.000){\circle*{4.4}}
\linethickness{0.5pt}
\put(111.207,54.000){\circle{4.4}}
\put(111.207,45.000){\line(0,1){1.15}}
\put(111.207,48.000){\line(0,1){1.15}}
\put(111.207,51.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(111.207,41.000){\line(1,0){63.784}}
\put(111.207,41.000){\circle*{4.4}}
\linethickness{0.5pt}
\put(177.191,41.000){\circle{4.4}}
\put(177.191,32.000){\line(0,1){1.15}}
\put(177.191,35.000){\line(0,1){1.15}}
\put(177.191,38.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(177.191,28.000){\line(1,0){14.809}}
\put(177.191,28.000){\circle*{4.4}}
\put(307.000,115.000){\makebox(0,0){$(C,A)=(10\,348\,440,119)$}}
\linethickness{0.3pt}
\put(224.000,25.000){\line(1,0){175}}
\put(224.000,25.000){\line(0,1){73}}
\put(217.000,28.000){\makebox(0,0){$1$}}
\put(222.000,28.000){\line(1,0){2}}
\put(217.000,41.000){\makebox(0,0){$2$}}
\put(222.000,41.000){\line(1,0){2}}
\put(217.000,54.000){\makebox(0,0){$3$}}
\put(222.000,54.000){\line(1,0){2}}
\put(217.000,67.000){\makebox(0,0){$4$}}
\put(222.000,67.000){\line(1,0){2}}
\put(217.000,80.000){\makebox(0,0){$5$}}
\put(222.000,80.000){\line(1,0){2}}
\put(217.000,93.000){\makebox(0,0){$6$}}
\put(222.000,93.000){\line(1,0){2}}
\put(399.000,25.000){\line(0,-1){3}}
\put(399.000,15.000){\makebox(0,0){$1$}}
\put(358.615,25.000){\line(0,-1){3}}
\put(358.615,15.000){\makebox(0,0){$10^{-3}$}}
\put(318.231,25.000){\line(0,-1){3}}
\put(318.231,15.000){\makebox(0,0){$10^{-6}$}}
\put(277.846,25.000){\line(0,-1){3}}
\put(277.846,15.000){\makebox(0,0){$10^{-9}$}}
\put(237.462,25.000){\line(0,-1){3}}
\put(237.462,15.000){\makebox(0,0){$10^{-12}$}}
\put(312.000,3.000){\makebox(0,0){Additive error $\varepsilon$}}
\linethickness{1pt}
\put(224.000,93.000){\line(1,0){20.293}}
\linethickness{0.5pt}
\put(246.493,93.000){\circle{4.4}}
\put(246.493,71.000){\line(0,1){1.15}}
\put(246.493,74.000){\line(0,1){1.15}}
\put(246.493,77.000){\line(0,1){1.15}}
\put(246.493,80.000){\line(0,1){1.15}}
\put(246.493,83.000){\line(0,1){1.15}}
\put(246.493,86.000){\line(0,1){1.15}}
\put(246.493,89.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(246.493,67.000){\line(1,0){15.447}}
\put(246.493,67.000){\circle*{4.4}}
\linethickness{0.5pt}
\put(264.140,67.000){\circle{4.4}}
\put(264.140,58.000){\line(0,1){1.15}}
\put(264.140,61.000){\line(0,1){1.15}}
\put(264.140,64.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(264.140,54.000){\line(1,0){60.149}}
\put(264.140,54.000){\circle*{4.4}}
\linethickness{0.5pt}
\put(326.489,54.000){\circle{4.4}}
\put(326.489,45.000){\line(0,1){1.15}}
\put(326.489,48.000){\line(0,1){1.15}}
\put(326.489,51.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(326.489,41.000){\line(1,0){66.258}}
\put(326.489,41.000){\circle*{4.4}}
\linethickness{0.5pt}
\put(394.948,41.000){\circle{4.4}}
\put(394.948,32.000){\line(0,1){1.15}}
\put(394.948,35.000){\line(0,1){1.15}}
\put(394.948,38.000){\line(0,1){1.15}}
\linethickness{1pt}
\put(394.948,28.000){\line(1,0){4.052}}
\put(394.948,28.000){\circle*{4.4}}
\end{picture}
\caption{Minimum number of weights $s_\varepsilon(C,A)$ on two logarithmic error scales. The filled endpoint applies at each threshold. The first drop is from five to three on the left and from six to four on the right.}\label{fig:thresholds}
\end{figure}

\textbf{Theorem 10.} Let $Q=C/A$. The following bounds hold with absolute constants.
\begin{equation}
\Delta_2<4/(3Q),\qquad \Delta_3\le100Q^{-3/2},\qquad
\Delta_4\le 1792\,Q^{-2}.
\end{equation}

Four is the smallest number of weights for which a uniform $O(Q^{-2})$ estimate holds. Along a sequence with $A\to\infty$, $C=3A(A+1)^2/2$ and $Q^{3/2}\Delta_3\to1/(2\sqrt6)$. More precisely $\Delta_3=O(\min\{A,\sqrt Q\}Q^{-2})$. For fixed $A$ this gives $\Delta_3=O_A(C^{-2})$.

The two-weight constant is sharp by Corollary 11.1. The four-weight constant is deliberately conservative. We prove the upper bounds first and give an exact four-weight family in Section 7.2.

\subsection{A uniform four-weight bound}

\textbf{Two and three weights.} For $C>4A$, steps 1 and 2 of Theorem 6 give the exact expression
\begin{equation}
\Gamma_2=1+\max_{A\le e\le R/2}
\frac{\lfloor R/e\rfloor-1}{\lfloor C/e\rfloor}.
\end{equation}

Deleting the heavy item leaves just one light type, and the examples in step 1 attain these gains. To bound the loss, choose a used weight $e$ of largest remainder $r=C\bmod e$ in an optimal residual packing. Put $q=\lfloor C/e\rfloor$ and $y=Q/q$. Every used weight $w$ earns at most $w/(C-r)$, and the total residual weight is at most $R-e$. Hence $\Gamma-1\le(R-e)/(qe)<1/2-1/(2q)$ since $2R<C$ and $r<e$.

Compare with two choices in the formula. Weight $A$ gives $\Gamma_2\ge3/2-2/Q$ by Theorem 6, so $Q\Delta_2<2-y/2$. Weight $e$ is admissible since $2e\le R$ and gives $\Delta_2\le(R\bmod e)/(qe)<1/q$. Thus

\[
Q\Delta_2<\min\{2-y/2,y\}\le4/3.
\]

For $C\le4A$ the only positive gap is $1/12$ at $(12,3)$ by Theorem 5. For the four-weight estimate we may assume $C\ge16A$ since $\Gamma<3/2$.

We record prices which work on every subset of a short interval. For $a_0\le w\le d\le C/4$ write $r_w=C\bmod w$, and set
\begin{equation}
u_w=\begin{cases}
w/(C-r_w) & r_w<a_0,\\
(1-2d^2/C^2)w/C & r_w\ge a_0 .
\end{cases}
\end{equation}

These prices are feasible simultaneously. In the second case any extra item earns at most $r_w/(C-d)$. The reduction in the pure packing of linearly priced items covers this excess over $r_w/C$, since $2(1-d/C)^2\ge1$.

\textbf{An explicit three-weight guarantee.} Consider an optimal residual packing. For $Q\ge1024$ and $A\ge\sqrt Q$, take a weight $e$ of largest remainder $r_e$ among those used. Then $e\le4A-4$ and $Y=\Gamma-1\le(R-e)/(C-r_e)$. Put $l=\lceil e/\sqrt Q\rceil\le2e/\sqrt Q$. Start with $\lfloor R/e\rfloor$ copies of $e$ and change $t=\lfloor(R\bmod e)/l\rfloor$ copies to $e+l$. There are enough copies since $t\le\sqrt Q$ and $\lfloor R/e\rfloor\ge Q/8-2>\sqrt Q$. Reserve one of the heaviest items as companion. On the interval $[e,d']$ with $d'=e+l\le5A$, use the simultaneous prices above. Unchanged copies have density $1/(C-r_e)$. Relative to this density a changed copy costs at most
\begin{equation}
\left(\frac1{1-d'/C}+\frac{2d'}C\right)\frac{(d')^2}{C^2}.
\end{equation}

This follows by subtracting the lower density $(1-2(d')^2/C^2)/C$. The factor in parentheses is below two. The slack and the extra companion weight total at most $2l$. Thus $\Delta_3\le 2t(d'/C)^2+2l/(C-e)<72Q^{-3/2}$.

\textbf{The cost of one unit.} Use the minimum-support maximizer with the recursive prices of Section 6.1. For $C\ge32A^2$, take $e$ instead to be a densest used type. Put $I=1$ if $R\bmod e\ne0$ and either $e=A$ or $r_e=e-1$, and put $I=0$ otherwise. As in Appendix B,
\begin{equation}
Y\le \frac{R-e-I}{C-r_e}+\frac{2e+2}{C(C-r_e)}.
\end{equation}

Only $I=1$ with maximum used weight $e$ needs explanation. If the support contains only $e$, at least one unit remains unused. Otherwise $r_e=e-1$ and the lightest used type $u<e$ fits as an extra item. Its price is $1/\lfloor C/u\rfloor\ge u/C\ge2/C$. Multiplying $(R-e)/(C-r_e)$ by $1-2/C$ gives the bound since $C-2R\le2$.

When $R\bmod e=0$ take $e$ alone. Otherwise use $e$ and its neighbor $e+1$ if $I=1$, or $e-1$ if $I=0$. Then $r_e$ is below both weights. Fill $R-e-I$ exactly with fewer than $e$ copies of the neighbor to match the residue modulo $e$, and copies of $e$ otherwise. This is possible since $R-e-I\ge e(e+1)$ by $e\le4A-4$. With $d'$ the larger weight of this new pair, $d'/C\le1/8$. The preceding per-copy cost estimate has factor at most $3/2$. Hence
\begin{equation}
\Delta_3\le \frac{3e(d')^2}{2C^2}+\frac{2e+2}{C(C-e)}
\le100 A^3/C^2 .
\end{equation}

For $Q\ge1024$ and $A<\sqrt Q$ we have $C\ge32A^2$, so this is at most $100Q^{-3/2}$. For $Q<1024$ use $\Delta_3\le\Delta_2<4/(3Q)$. This proves the uniform and fixed-$A$ estimates.

\textbf{Bounding the mass that can lose density.} Consider a maximizing residual packing as in Section 6.1 with minimum $a_0$, maximum $d$, and total mass $W\le T=R-d$. We may assume at least four distinct residual weights, so $g=d-a_0\ge3$. Let $P$ be the total weight of occurrences with $r_w\ge a_0$, and let $b$ be the largest remainder below $a_0$ among the used weights. The minimum weight itself has such a remainder. We show
\begin{equation}
gP\le108d^2.
\end{equation}

For $r_w<a_0$ the density is at most $1/(C-r_w)$. Otherwise the main-item test admits the smallest type, whose price is at least $a_0/C$. The density is then at most $(1-a_0/C)/(C-r_w)$. With $k=0$ or $a_0$, respectively, we have
\begin{equation}
\frac{C(C-k)}{C-r_w}=C+(r_w-k)+\frac{r_w(r_w-k)}{C-r_w}\le C+(r_w-k)+2d^2/C.
\end{equation}

Summing with weights as coefficients and using $W\le C/2$ gives
\begin{equation}
C^2Y\le CW+b(W-P)+gP+d^2\le CT+bT+(g-b)P+d^2 .
\end{equation}

Only $W$ increases to $T$ in the last step. The mass $P$ stays fixed, regardless of the sign of $g-b$.

If $b\le5g/4$, then $b(T-P)+gP\le5gT/4\le5gC/8$. Put $l=1+\lfloor4a_0^2/C\rfloor$. Start with $\lfloor R/a_0\rfloor$ items of weight $a_0$ and increase as many as possible by $l$ while staying within $R$. There are enough items since $(R\bmod a_0)/l<C/(4a_0)$. Use linear prices $w/C$ and set aside one of the heaviest items as the companion. The slack before reservation is at most $l-1$. Removing the companion leaves weight at least $R-a_0-2l+1$. Thus
\begin{equation}
C(R-a_0-1)-8a_0^2\le C^2Y\le CT+5gC/8+d^2.
\end{equation}

It follows that $(3g/8-1)C\le9d^2$. Since $g\ge3$, this gives $gC/24\le9d^2$, and $P\le C/2$ gives the claim.

Suppose $b>5g/4$. We may take $T\ge4d^2/g$, since otherwise $gP<4d^2$. Choose a used $e$ with $r_e=b$. Fill $T$ exactly with items from $[a_0,d]$, all of weight $e$ except at most $3d/g$ items. Indeed, if $d-e\ge g/2$, increase some of $\lfloor T/e\rfloor$ copies by a total of $T\bmod e$. Otherwise decrease some of $\lceil T/e\rceil$ copies, using $e-a_0>g/2$. At most $\lceil2e/g\rceil$ copies have to change and $\lfloor T/e\rfloor\ge4d/g-1$ are available.

Use the prices $u_w$ above and complete the packing as in Theorem 6. The unchanged items have density at least $1/C+b/C^2$. The changed items have total weight at most $3d^2/g$ and density at least $1/C-2d^2/C^3$. Hence
\begin{equation}
C^2Y\ge CT+bT-3bd^2/g-d^2 .
\end{equation}

Comparing gives $(b-g)P\le2d^2+3bd^2/g$, so $gP\le23d^2$ since $g/(b-g)<4$ and $b/(b-g)<5$.

\textbf{Preserving weight and item count.} Reprice the original packing by $u_w$. Only occurrences counted in $P$ can lose. The total loss is at most
\begin{equation}
gP/C^2+4d^2P/C^3\le110d^2/C^2 .
\end{equation}

For these prices maximize profit over nonnegative real multiplicities on the original weights at the original total weight and item count. At a vertex at most two multiplicities are positive. Round them down. Since the item count is integral, at most one item is missing. Its required weight is integral and belongs to $[a_0,d]$, being a convex combination of the two weights. Insert it at its price $u_w$, even if this weight was absent from the original menu. The simultaneous feasibility above is crucial here. The extra loss is at most $2d^2/C^2$, because the fractional items and their replacement have equal weight at most $d$ and densities between $1/C-2d^2/C^3$ and $1/(C-d)$.

The resulting packing has at most three light types and still weighs at most $R-d$. A companion with the highest light price fits, and the heavy type brings the count to at most four. Since $112d^2\le1792A^2$, this proves the asserted upper bound.

\subsection{Three consecutive light weights and a cubic capacity}

The obstruction to using only three weights is a parity condition. The residual packing needs many savings of two units and just one saving of one unit. If only one smaller weight is available, the same total saving becomes much more expensive.

\textbf{An exact family.} For an integer $n\ge3$, put
\begin{equation}
e=4n+1,\quad A=e-2,\quad C_0=24n^2 A=\tfrac32(e-1)^2(e-2),
\quad D=(e+5)/2.
\end{equation}

Take $C=C_0$, or add any nonnegative multiple of twice the least common multiple of $e-2,\ldots,e+2$. With $r=e-3$ we claim that
\begin{equation}
s(C,A)=4,\qquad
\Delta_3=\frac{(e-3)e(e+3)}{4C(C-r)} .
\end{equation}

No primality is needed. The capacity is even, $r_{e-2}=r_{e-1}=0$ and $r_e=r$. Since $2R=C-2$ and $e$ is odd, $R\equiv-D\pmod e$. Also $C\equiv-18\pmod{e+1}$ and $C\equiv-54\pmod{e+2}$. For the former use $(e-1)^2/2\equiv2\pmod{e+1}$ since $e+1$ is even. For the latter $e+2$ is odd. It follows that $r_{e+1}\le e-2$ and $r_{e+2}\le e$. Indeed $e+1\ge14$ is two modulo four and divides neither $16$ nor $17$, while $e+2\ge15$ is three modulo four and cannot divide $53$.

Use the cost comparison of Section 6.2, with $U=2e-r=e+3$. If the largest residual weight $d$ differs from $e$, every used weight $w$ satisfies $2d-r_w\ge U+1$. For $w=e$ use $d>e$, for $w\ge e+3$ use $r_w<w$, and otherwise use the remainders just computed. Hence
\begin{equation}
E\ge\frac{C-(U+3)r}{2}>r(e-1)D.
\end{equation}

At $C=C_0$ twice the difference in the last inequality is $e(e^2-16e+43)/2>0$ for $e\ge13$. Thus we may focus on $d=e$ and exact fills, since even one unit of slack costs $C$.

Let $x,y$ count copies of $e-1,e-2$. An exact fill of $R-e$ requires $x+2y=D+le$ for an integer $l\ge0$. The cost at pure prices is $r((e-1)x+(e-2)y)$. If $l\ge1$, it is at least $r(e-2)(D+e)/2>r(e-1)D$ since $e>9$. For $l=0$, replacing two unit savings by one double saving decreases the cost by $re$. As $D$ is odd, the minimum uses $x=1$, $y=(D-1)/2$. With only three types in all, the heavy item and $e$ leave room for just one smaller type, so $x=D$, $y=0$ is best.

Both packings can be filled out with copies of $e$ since $R-e\ge D(e-1)+e$. All three light remainders are below $A$, so the pure prices can be used simultaneously and Theorem 6 completes the packing. The difference in costs is $re(D-1)/2$. Division by $C(C-r)$ proves the claim for all menus. In particular at $C=C_0$, as $n\to\infty$,
\begin{equation}
Q=24n^2,\qquad Q^{3/2}\Delta_3\longrightarrow \frac1{2\sqrt6},
\qquad Q^2\Delta_3/A\longrightarrow \frac14.
\end{equation}

The exact gaps in Table~\ref{tab:7} at $C_0$ can also be obtained from the support-restricted calculation above. This completes the proof of Theorem 10.

\begin{table}[!htb]
\centering\small
\caption{Three consecutive light weights and the loss from using only three types in all.}\label{tab:7}
\begin{tabular}{@{}lcccc@{}}
\toprule
$A$ & $C_0$ & $D$ & Optimal $(x,y)$ & $\Delta_3$ \\
\midrule
$11$ & $2376$ & $9$ & $(1,4)$ & $5/54054$ \\
$15$ & $5760$ & $11$ & $(1,5)$ & $7/194688$ \\
$51$ & $206856$ & $29$ & $(1,14)$ & $175/201788028$ \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Corollary 10.1 (accuracy needed to retain a given support).}
For $j\ge2$ write $E_j(A)=\max_{C\ge A}\Delta_j(C,A)$. If $3\le k\le s(A)$, then $E_{k-1}(A)>0$ and
\begin{equation}\label{eq:threshold}
 s_\varepsilon(A)\ge k\quad\Longleftrightarrow\quad
 0\le\varepsilon<E_{k-1}(A)\qquad(\varepsilon\ge0).
\end{equation}
In particular, for $5\le k\le s(A)$,
\begin{equation}\label{eq:accuracy}
 0<E_{k-1}(A)\le1792\left(\frac{A}{T_k(A)}\right)^2 .
\end{equation}
For any sequence $k=k(A)$ as in Theorem~9,
\begin{equation}\label{eq:bits}
 \liminf_{A\to\infty}
 \frac{\log_2(1/E_{k(A)-1}(A))}{a\sqrt{a/\log_2 a}}
 \ge 2\sqrt{\frac{\gamma}{2\sigma+1}}.
\end{equation}

\textbf{Proof.} At fixed $A$ the nonnegative gaps $\Delta_j$ for $j\ge2$ tend to zero by Theorem~10, so each maximum exists. The gap $\Delta_{k-1}$ is positive precisely when $s(C,A)\ge k$. Thus it is positive at $T_k(A)$ and any maximizing capacity is at least $T_k(A)$. A tolerance equal to the gap already permits $k-1$ types. Maximizing over capacities gives the strict threshold~\eqref{eq:threshold}. For $k\ge5$, use $\Delta_{k-1}\le\Delta_4\le1792(A/C)^2$ at a maximizing capacity. This proves~\eqref{eq:accuracy} without assuming the first occurrence maximizes the gap. Finally,
\[
 \log_2(1/E_{k-1}(A))\ge 2a(\log_A T_k(A)-1)-\log_2 1792 .
\]
Apply Theorem~9 to obtain~\eqref{eq:bits}.

For $k=s(A)$, the interval on which $s_\varepsilon(A)=s(A)$ is exactly $[0,E_{s(A)-1}(A))$ once $s(A)\ge3$. Its length tends to zero faster than every fixed inverse power of $A$. This quantifies the distinction between the two limits in the introduction.

\subsection{The precision required to see a large support}

\textbf{Theorem 11.} For every sufficiently large $A$ there is a progression of capacities on which $m=s(C,A)\ge a-\log_2 a-O(1)$, with $a=\log_2 A$. On this progression $\Delta_2=\Theta(Q^{-1})$ and, with absolute constants $c_1,c_2>0$,
\begin{equation}
c_1\,2^{-j}Q^{-2}\le \Delta_j\le c_2 Q^{-2}
\qquad (3\le j<m).
\end{equation}

Thus for every fixed $j\ge4$ the uniform exponent two in Theorem 10 cannot be increased. Along each of these progressions, for fixed $A$, three weights already give the correct first-order term, but any smaller support than $m$ loses at the second order.

\textbf{Proof.} Use the primes of Lemma 8.1 in $[5A/4,3A/2]$, with the same proof restricted to this interval. In Section 6.4 replace $b_i$ by $B_i=l\,2^{k-i}$ with $l=\lfloor A/(100\cdot2^k)\rfloor$. Then $l\ge k$ for large $A$ by $2^k\le2^{-4J}A/a$ and $J\ge10$. Also $\sum_i B_i\le A/100$. The same cost bounds hold with room to spare. In particular $\sum P_i+e\le e(2D+A/100+k+1)<Ar/2$ for large $A$. All unselected weights, nonzero slack, $d\ne e$ and offset sums greater than $D$ therefore incur an excess cost of at least a constant times $A^2$.

Consider the remaining case with a heavy item and at most $j$ types. There can be at most $j-2$ selected weights below $e$. At the first multiplicity differing from one, the parity argument in Section 6.4 forces at least three copies. Its index $i$ is at most $j-2$, since otherwise all $j-2$ earlier weights and this one occur. The adjusted cost increase is at least
\begin{equation}
2B_i-\sum_{n>i}(B_n+1)=l(2^{k-i}+1)-(k-i)\ge l\,2^{k-i}.
\end{equation}

Restoring the factor $e$ and allowing the rounding loss of less than $e$ yields excess cost $\Omega(A^2 2^{-j})$. The same bound covers a packing without a heavy item via step 1 of Theorem 6. This proves the lower estimate.

For the three-weight upper estimate, $e-D\ge A$ and $r<e-D$. One copy of $e-D$ and copies of $e$ fill $R-e$. Their pure prices coexist and their total cost is $O(A^2)$. Finally $\Gamma_2\le3/2-1/Q$ by the formula in Section 7.1. Here $\Gamma=1+(R-e)/(C-r)-O(A^2/C^2)$ and $2e-r=U\le1.52A$. Since $Q$ grows, the two-weight gap is $\Omega(Q^{-1})$ as claimed.

\subsection{Sharp rates for fixed type limits}

\textbf{Corollary 11.1.} To state the sharp orders without any restriction to a subsequence, put $D_j(T)=\sup\{\Delta_j(C,A):2\le A\le C,\ C/A\ge T\}$. As $T\to\infty$ we have
\begin{equation}
TD_2(T)\to4/3,\qquad
D_3(T)=\Theta(T^{-3/2}),\qquad
D_j(T)=\Theta_j(T^{-2})\quad(j\ge4\text{ fixed}).
\end{equation}

Theorem 10 gives the upper bounds. For $j=3$ take the first $n$ with $Q=24n^2\ge T$ in Section 7.2. For fixed $j\ge4$ choose $A$ with $m>j$ in Theorem 11 and take the first progression member with $Q\ge T$. Both choices give $Q/T\to1$.

\textbf{Sharpness for two weights.} We force every light weight except one to divide $C/2$ in the range that can improve on $A$. Fix a prime $e\ge13$, put $A=\lfloor3e/4\rfloor$ and take large capacities in the progression

\[
C\equiv0\pmod{M},\qquad C\equiv-4\pmod e,\qquad
M=2\,\mathrm{lcm}\{j:A\le j<2A,\ j\ne e\}.
\]

Here $\gcd(M,e)=1$, $q=\lfloor C/e\rfloor$ is odd and $R=(q+1)e/2-3$. For $A\le j<2A$ with $j\ne e$, the formula in Section 7.1 gives $3/2-2j/C$. At $e$ it gives $3/2-3/(2q)\le3/2-2A/C$ since $3C\ge4Aq$. For $j\ge2A$, the inequality $\lfloor C/j\rfloor\ge2\lfloor R/j\rfloor$ bounds the ratio by $3/2-j/C$. Thus $\Gamma_2=3/2-2A/C$.

Price $e-3,e,C-R$ at $(e-3)/C,1/q,1-1/q$, respectively. The light remainders are $0$ and $e-4$, both below $e-3\ge A$, and the heavy item can take an extra $e$. Hence $H=1$. One item of each outer weight and $(q-1)/2$ copies of $e$ fill $C$ with profit $V$ satisfying

\[
Q(V-\Gamma_2)=2+\frac{e-3}{A}-\frac{3Q}{2q}
\longrightarrow 2-\frac{e+6}{2A}\qquad(C\to\infty).
\]

For fixed $e$ take the first member with $Q\ge T$. Then $Q/T\to1$ and $TD_2(T)\ge(T/Q)Q(V-\Gamma_2)$. Letting $T$ tend to infinity and then $e$ tend to infinity through primes gives the lower limit $4/3$.

Since $\Gamma_1=1$ and $\Gamma$ approaches $3/2$ at fixed $A$, we have $D_1(T)=1/2$. For target error $Q^{-p}$, the least fixed number of types that suffices uniformly for all large $Q$ is two for $0<p<1$, three for $1\le p<3/2$ and four for $3/2<p<2$. In particular two types suffice for $4/(3Q)$ but fail for $1/Q$. For $p>2$ no fixed number works. The constants at $p=3/2$ and $p=2$ remain open.

\textbf{Corollary 11.2 (errors depending on the minimum weight).}
Let the tolerance depend on $A$ alone, allowing the capacity to vary. Fix $p>0$, take $b\ge2$ with $b>1+p/2$ and use $\delta$ from~\eqref{eq:saving}. Then
\begin{equation}\label{eq:invpower}
 \limsup_{A\to\infty}\frac{s_{A^{-p}}(A)}{s(A)}
 \le\min\left\{\frac p2,\ \max\left\{\frac23,\frac{p+2}6\right\},\ 1-\delta\right\}.
\end{equation}
In particular the upper limit is at most $2/3$ for $p=2$. For some absolute $D_0>0$ we also have
\begin{equation}\label{eq:exponential}
 \lim_{A\to\infty}\frac{s_{2^{-D_0 A}}(A)}{s(A)}=1.
\end{equation}

\textbf{Proof.} By Theorem~10, four types suffice once $C\ge\sqrt{1792}\,A^{1+p/2}$. For smaller capacities use $s_\varepsilon(C,A)\le s(C,A)$. The bound~\eqref{eq:Qsize} gives the coefficient $p/2$ of $a$, while Theorem~9 gives $1-\delta$ since $C\le A^b$ eventually. For $C\le A^{5/3}$ use~\eqref{eq:Qsize} to get coefficient $2/3$. Above this point~\eqref{eq:localwidth} gives
\[
 d-A\ll\max\{A^{(p+2)/6},A^{2/3}\}.
\]
Apply~\eqref{eq:spread} and divide by $s(A)\sim a$. This proves~\eqref{eq:invpower}.

At the first capacity in the progression of Theorem~11, $\log_2 C=O(A)$ by the modulus bound in Section~6.4. Thus for $m=s(C,A)\sim a$ we have $\Delta_{m-1}\ge c_1 2^{1-m}Q^{-2}>2^{-D_0 A}$ for a sufficiently large absolute $D_0$. This forces at least $m$ weights and proves~\eqref{eq:exponential}. It recovers the leading term without asserting equality with $s(A)$.

\subsection{The eventual answer at fixed error}

\textbf{Theorem 12.} For every fixed $\varepsilon>0$, Table~\ref{tab:8} gives $s_\varepsilon(A)$ for all sufficiently large $A$.

\begin{table}[!htb]
\centering\small
\caption{Eventual type requirements at a fixed tolerance. The sufficient bounds on $A$ need not be sharp.}\label{tab:8}
\begin{tabular}{@{}lcc@{}}
\toprule
Additive error & Minimum number in the worst case & Sufficient condition \\
\midrule
$0<\varepsilon<1/28$ & $3$ & $A\ge(100/\varepsilon)^{4/3}$ \\
$1/28\le\varepsilon<1/2$ & $2$ & $A\ge13$ \\
$\varepsilon\ge1/2$ & $1$ & $A\ge2$ \\
\bottomrule
\end{tabular}
\par\vspace{2pt}
\end{table}

\textbf{Proof.} At $C=9A$ and $A\ge81$, every $k=\lfloor R/w\rfloor$ in the two-type formula is at most four and $\lfloor C/w\rfloor\ge2k$. Hence $\Gamma_2\le1+3/8$. The comparison from Section 6.1 with $q=7$, $y=A+1$ and $z=\lfloor(9A-y)/7\rfloor+1$ gives $\Gamma_3\ge1+2/7+1/8$. The difference is at least $1/28$, so both bounds of Section 6.1 are sharp. In particular, $\Delta_2(9A,A)=1/28$.

For $Q\le\sqrt A$ Section 6.1 gives $\Delta_3=0$ and $\Delta_2\le1/28$. Above this range Theorem 10 gives $\Delta_3<100A^{-3/4}$ and $\Delta_2<4/(3\sqrt A)$. The latter is at most $1/28$ when $A\ge1394$. This gives a proof of the eventual classification without any finite search. For the sharper second threshold $A\ge13$ use Proposition C.3, which also supplies the exact cutoff for every smaller $A$. One type has ratio one and $\sup_C\Gamma(C,A)=3/2$ at every fixed $A$. Thus the remaining cutoff is exactly $1/2$.

This proves the first iterated limit in the introduction. For the other, fix $A$ and take the first capacity $C_*(A)$ attaining $k=s(A)$. If $k>1$, then $\Delta_{k-1}(C_*,A)>0$. Below this gap, $k\le s_\varepsilon(A)\le s(A)=k$. For $k=1$ equality is automatic. Theorem 8 now gives the divergent limit.

There is also a finite procedure for every rational $0<\varepsilon<1/2$. Start with two types, which are needed at some capacity. By Theorem 10 only capacities $C<4A/(3\varepsilon)$ can require more. The supplied program uses the looser cutoff $3A/(2\varepsilon)$. For those, use the size-restricted formula at the start of this section. Appendix C simplifies the calculation for $C\le A^{3/2}$.

\textbf{A finite classification.} For $A=37$ we can give every threshold down to error $1/3000$. The first capacity requiring five weights is $T_5(37)=719$. The peak gaps are
\[
\begin{array}{c|cc}
 j & E_j(37) & \text{all maximizing capacities}\\ \hline
 3 & 2/899 & 1181,\ 1182\\
 4 & 1/2907 & 719,\ 720
\end{array}
\]
At $C=1181,1182$, take weights $(37,40,41,C-590)$, prices $(1/31,1/29,1/28,27/28)$ and counts $(6,1,8,1)$. Deleting weight $40$ and taking counts $(7,8,1)$ gives the smaller optimum. The upper certificates of Appendix~D give $\Gamma=5315/3596$ and $\Gamma_3=183/124$. The same appendix treats $719,720$ and explains how to exclude all other capacities.

Applying~\eqref{eq:threshold}, $E_2(37)=1/28$ from Appendix~C and the one-type cutoff gives
\begin{equation}\label{eq:stair}
 s_\varepsilon(37)=
 \begin{cases}
 5 & 1/3000\le\varepsilon<1/2907,\\
 4 & 1/2907\le\varepsilon<2/899,\\
 3 & 2/899\le\varepsilon<1/28,\\
 2 & 1/28\le\varepsilon<1/2,\\
 1 & 1/2\le\varepsilon .
 \end{cases}
\end{equation}
For the first row the sweep at $1/3000$ supplies the upper bound of five, and the strict gap at $719$ supplies the lower bound. At $1/2907$, capacity $720$ itself needs only three weights, yet four are necessary in the worst case over capacities. We make no assertion here about the exact classification below $1/3000$.

\subsection{A uniform bound over all minimum weights}

\textbf{Corollary 12.1.} Set $M(\varepsilon)=\sup_{A\ge2}s_\varepsilon(A)$ and $b=\log_2(1/\varepsilon)$. For $\varepsilon\ge1/2$ we have $M=1$. For $1/12\le\varepsilon<1/2$ we have $M=2$, and for $1/28\le\varepsilon<1/12$ we have $M=3$ by Proposition C.3. As $\varepsilon$ decreases to zero,
\begin{equation}
\log_2 b-\log_2\log_2 b-O(1)
\le M(\varepsilon)\le\tfrac12(b+\log_2 b)+O(1).
\end{equation}

Indeed, if $s_\varepsilon(C,A)>4$, then $Q>\sqrt A$ by Theorem~8 and $\varepsilon<\Delta_4\le1792/Q^2$ by Theorem~10. Thus $\sqrt A<Q<\sqrt{1792/\varepsilon}$. In particular $s_\varepsilon(A)\le4$ once $A\ge1792/\varepsilon$. For the remaining range, substitute this upper bound on $Q$ in~\eqref{eq:Qsize} and use $s_\varepsilon(C,A)\le s(C,A)$. This gives the upper bound on $M$. At bounded $Q$ the number of items itself is bounded.

For the lower bound, the first capacity in the progression of Theorem 11 satisfies $\log_2 C=O(A)$, and the loss from omitting even the last necessary weight is at least $2^{-O(A)}$. Choose $A=\lfloor c b\rfloor$ for a sufficiently small absolute $c>0$. This forces all $m$ weights. Determining the order of $M(\varepsilon)$ remains open.

\textbf{Computability.} For a positive rational $\varepsilon<1/28$, the eventual value three is known from Theorem 12. To compute $M(\varepsilon)$ start at three and check only $A<(100/\varepsilon)^{4/3}$ and $C<4A/(3\varepsilon)$. For each pair, keep the best value by type limit in Corollary 7. All sizes of interest are polynomial in $1/\varepsilon$. Hence the number of bit operations is at most $2^{O(b^2)}$ times a polynomial in the encoding length of the tolerance. The same time bound, with an additional polynomial dependence on $\log A$, holds for $s_\varepsilon(A)$ with $A$ given. These are bounds on exhaustive search.

\section{Deadline restarts}

Each independent run succeeds by step $d$ with probability $p(d)$, nondecreasing with $p(0)=0$. Choose run lengths in advance. If $p(d)=1$ for some $d\le B$, a single run and an optimal unrestricted schedule both succeed surely. Otherwise set $g(d)=-\ln(1-p(d))$. The failure probability for productive lengths $d_i$ is $e^{-\sum_i g(d_i)}$. Conversely every finite profit table as in Section 2 arises from such probabilities.

Lorenz~\cite{Lorenz2016,Lorenz2021} studies fixed deadlines and gives an example of a mixed schedule improving on all fixed periods. Silverthorn~\cite{Silverthorn2012} uses a logarithmic knapsack formulation in algorithm portfolios. We maximize the loss from imposing a fixed period, including the final partial run. The period can depend on the deadline.

Charge $\tau$ integer steps per restart, with the first start free. Put $C=B+\tau$, $A=\tau+1$ and $u(d)=g(\max\{0,d-\tau\})$. Adding $\tau$ to each run length charges exactly one extra start, absorbed by the enlarged capacity. Conversely discard parts below $A$ and subtract $\tau$ from each other part. A productive period of length $w$ becomes $w+\tau$, and the remainder earns exactly $u(C\bmod(w+\tau))$. Every nondecreasing table vanishing below $A$ arises this way.

Let $F$ and $S$ denote the best fixed and unrestricted log profits. Set $\lambda=\rho_B$ for $\tau=0$ and $\lambda=\Gamma(C,A)$ for $\tau\ge1$. By Theorems 1, 5 and 6, $S\le\lambda F$ sharply. For positive costs, a strict loss is possible precisely when $B\ge2\tau+4$ and $(\tau,B)\ne(1,7)$.

\textbf{Corollary 13.} The maximum loss in success probability is zero if $\lambda=1$. For $\lambda>1$ it is
\begin{equation}
\max_p(e^{-F}-e^{-S})=(1-1/\lambda)\lambda^{-1/(\lambda-1)}.
\end{equation}

Indeed $e^{-F}-e^{-\lambda F}$ has a unique maximum at $F=\ln(\lambda)/(\lambda-1)$. Rescale any extremal menu accordingly. For fixed $\tau$, $\lambda<3/2$ and $\lambda\to3/2$ by Theorem 1 and, for positive costs, the repeated weight $A$ in Theorem 6. The supremum over deadlines is $4/27$, never attained.

\section*{Conclusions and open questions}

The capacity fixes a sharp guarantee for the one-extra-item rule. A lower bound on weights changes the size of the smallest example attaining it. A support of $\log_2 A-O(\log\log A)$ weights requires both a large capacity and high accuracy. Theorem~9 bounds the first such capacity from below, and Corollary~10.1 translates the bound into a necessary precision. Even a tolerance of $A^{-2}$ reduces the limiting upper fraction of necessary weights to at most $2/3$. A sufficiently small exponential tolerance recovers the full leading term. At fixed positive error, at most three weights eventually suffice.

How close is $s(A)$ to $\log_2 A$ within the remaining $O(\log\log A)$ term? The progressions in Section~6.4 give capacities at most exponential in $A$ for some supports within $O(\log\log A)$ of the maximum. They need not attain $s(A)$. It remains to determine the growth of $C_*(A)$, to decide whether the coefficient $2/3$ in~\eqref{eq:quadratic} can be reduced, to bound the error thresholds for large supports from below and to determine the order of $M(\varepsilon)$ in Section~7.6.

\pdfbookmark[1]{Appendix A}{appA}
\section*{Appendix A. The cost of fixing the extra item}

Sections A.2--A.3 extend the breakpoint test and identify the pairs $(B,m)$ for which Theorem 3 is sharp.

Throughout Appendix A, at least one optimum uses only weights $d$ with $md\le B$, where $1\le m\le B$, and $Z>0$. Set $K=\lfloor B/(m+1)\rfloor$, $M=(m+1)K$. The two-pass rule $L$ picks a densest type of weight $y\le K$. Every main type is repeated maximally and the only possible extra item is a single copy of the chosen backup. If no short type exists, take the best pure packing. The complete rule $H$ may add any one item.

\subsection*{A.1. Exact values with no weight promise}

\textbf{Proposition A.1.} For $m=1$ the infimum of $L/Z$ is given in Table~\ref{tab:9}, for every fixed tie-breaking convention.

\begin{table}[!htb]
\centering\small
\caption{The two-scan guarantee with $m=1$.}\label{tab:9}
\begin{tabular}{@{}lc@{}}
\toprule
Capacity & $\inf L/Z$ \\
\midrule
$1\le B\le3$ & $1$ \\
$B=5$ & $5/6$ \\
$B=9$ & $36/49$ \\
$B\ge4$ and $B\notin\{5,9\}$ & $2K/(3K-1)$ \\
\bottomrule
\end{tabular}
\end{table}

For the comparison in Table~\ref{tab:10}, Theorem 1 gives $\min H/Z=B/(B+c_B)$.

\begin{table}[!htb]
\centering\small
\caption{Sharp guarantees of the complete and two-scan rules at small capacities.}\label{tab:10}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Capacity & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
Complete rule & $1$ & $5/6$ & $6/7$ & $7/9$ & $4/5$ & $3/4$ & $10/13$ \\
Two scans & $4/5$ & $5/6$ & $3/4$ & $3/4$ & $8/11$ & $36/49$ & $5/7$ \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Proof.} At capacity at most three, the only mixed packing that needs consideration is $2+1$ at three. Whenever a unit item is present, the most valuable one is a legal backup in this case. For $B\ge4$ Theorem 3 gives $L/Z\ge2K/(3K-1)$.

\textbf{Ordinary capacities.} For $B\ge4$ take types $(K,K),(K-1,K-1),(B-K+1,2K)$. Choose backup weight $K$. All three remainders are smaller than $K$. If $B=2K$, packing copies of the second type earns at most $2K$. If $B=2K+1$, it can earn more only when $K-1$ divides $2K+1$, equivalently when $K-1$ divides three. This happens only at five and nine. At all other capacities $L=2K$ and the last two types together earn $3K-1$.

\textbf{Capacity five.} Normalize $L=1$. A unit item earns at most $1/5$ and a weight-two item at most $1/2$. Packing only these short weights earns at most $6/5$. A long item leaves $r\le2$. If a backup fits, Theorem 3 bounds the total by $1+(r-1)/5\le6/5$. Otherwise $r\le1$ and at most $1/5$ can be added. The types $(1,1),(3,4)$ give $L=5$ and $Z=6$.

\textbf{Capacity nine.} Normalize $L=1$ again and let $p$ be the backup density. With backup weight $y\le3$, we have $p\le1/(10-y)\le1/7$. For $y=4$ we have $p\le1/8$. Thus an all-short packing earns at most $9/7$. A long item earns $v$ and leaves $r\le4$.

If $r\ge y$, the test on that item gives $v+yp\le1$, so the total is at most $1+(r-1)/9\le4/3$, including $r=y=4$. If $r<y\le3$, the short profit is at most $p(y-1)\le(y-1)/(2y)\le1/3$. For $r<y=4$, a short suffix has weight at most three. By pure repetition, items of weights $1,2,3$ earn at most $1/9,1/4,1/3$ respectively. The suffix therefore earns at most
\begin{equation}
\max\{3/9,1/4+1/9,1/3\}=13/36.
\end{equation}

Hence $Z\le49/36$ even with unused capacity. The menu $(4,18),(2,9),(1,4),(6,36)$ attains $L=36$, $Z=49$ via $6+2+1$ when $y=4$. Choosing $y=2$ gives $45$ instead, equal to $H$.

\textbf{Ties.} In every construction with a designated tied backup, increase its profit by $\varepsilon>0$. This makes the choice unique. For a fixed backup both packing objectives are maxima of finitely many linear forms. Taking $\varepsilon$ down to zero gives the same infimum for any deterministic tie rule. All weights in these constructions satisfy the stated promise.

\subsection*{A.2. Exact computation for every \texorpdfstring{$B,m$}{B,m}}

For $K=0$ the value of both approximation ratios is one. Assume $K\ge1$. In computing their worst values, we may remove all weights above $\lfloor B/m\rfloor$. The promised optimum survives, and one can keep any chosen backup. The score of either rule can only decrease. When a tie rule depends on the removed types, use the perturbation argument of Section A.1 in the reduced menu.

\textbf{Proposition A.2.} Let $q_d=\lfloor B/d\rfloor$, $r_d=B\bmod d$. For each potential backup weight $y=1,\ldots,K$, put $I_d=1$ if $r_d\ge y$ and $I_d=0$ otherwise. Test the endpoints of $0\le z\le1/q_y$ and each point in that interval of the form
\begin{equation}
z=\frac{y}{q_d d+y I_d},\qquad 1\le d\le K.
\end{equation}

At each point form a menu with all weights up to $\lfloor B/m\rfloor$. Set $a_d=(1-I_d z)/q_d$. The price at $d\le K$ is $\min\{a_d,dz/y\}$ and that at $d>K$ is $a_d$. The largest ordinary knapsack value of these menus and one is exactly $\sup Z/L$. For $\max Z/H$, apply Theorem 4 to $C=b=B$ and the same weight range.

\textbf{Proof of Proposition A.2.} After scaling to $L=1$, the main-item test and the density test give the stated upper prices. They are simultaneously feasible with the selected backup. In particular $I_y=0$, so its price really is $z$. Between consecutive candidate points, the profit of any packing is affine in $z$. The best of finitely many such profits takes a maximum at an endpoint. This proves the upper bound.

Conversely, the menu of upper prices itself has $L\le1$ and satisfies the weight promise. If its optimal profit is positive, dividing it by $L$ can only increase the ratio. This proves equality. With free choice of a tied backup the supremum is attained. Under any other tie rule use a limiting perturbation.

\textbf{Reproduction.} The function \texttt{finite\_L} in \texttt{capacity.py} uses integer dynamic programming after clearing denominators. At $m=1$, the 9,935 candidate pairs through $B=80$ agree with Proposition A.1. The coefficient in Theorem 3 need not be sharp for every capacity, even with $m\ge2$. For example, $B=10,m=2$ gives $\sup Z/L=6/5$, below $1+2/9$.

\subsection*{A.3. When is the finite inequality sharp?}

\textbf{Theorem A.3.} Let $m,K\ge2$ and write $b=B-(m+1)K$. For $\delta=(K-1)/M$ Table~\ref{tab:11} gives the exact conditions for equality in the worst ratios.

\begin{table}[!htb]
\centering\small
\caption{Equality in the finite guarantee for $m,K\ge2$.}\label{tab:11}
\begin{tabular}{@{}lcc@{}}
\toprule
Worst ratio & Required remainder & Required $K$ \\
\midrule
$\sup Z/L=1+\delta$ & $b=m-1$ & $K=m$, $K=m+2$ or $K\ge2m+2$ \\
$\max Z/H=1+\delta$ & $b=m-1$ & $K=m$ \\
\bottomrule
\end{tabular}
\end{table}

When $K=1$, Theorem 3 already implies $H=L=Z$. The supremum in the first row allows any prescribed tie rule. We test equality with freely chosen ties by Proposition A.2.

\textbf{Proof.} Use the normalization and notation of Theorem 3. Its branch $r\ge y$ is strict here. Equality would require $r=K$ and $B=M$, yet $x\ge K+1$ implies $r\le K-m$ when $B=M$. Equality in either the short estimate $pB$ or the other long estimate requires
\begin{equation}
y=K,\qquad q=m+1,\qquad z=1/(m+1),\qquad p=1/M.
\end{equation}

Indeed $(y-1)/(qy)$ increases strictly with $y$ at fixed $q$ and is maximized only at these $y,q$. The capacity is full because $p>0$. Every used short weight $w$ must earn $w/M$. Its pure packing gives $B\bmod w\ge b$, hence $w\ge b+1$.

With no long items, equality in $pB$ forces $b=K-1$. Only weight $K$ can be used, and cannot fill that capacity. Thus there is a long item. Each such item must earn $1/m$ and leave $r=K-1$ when repeated $m$ times. Therefore $m(x-K)=b+1$. Since $0\le b\le m$ and $m\ge2$, necessarily $b=m-1$ and $x=K+1$.

If fewer than $m$ long items occur, $pB$ has positive coefficient in the final average. This gives $b=K-1$, so $K=m$. Conversely take types $(m,m),(m+1,m+1)$ at $B=M+m-1$. Each pure score is $M$, and neither remainder fits an item. Two short items and $m-1$ long ones fill $B$. Hence $Z=B$ and $H=L=M$.

\subsubsection*{A.3.1. A full group of long items}

Now suppose exactly $m$ long items occur. The residual weight $K-1$ must be filled by short weights $w\ge m$ with $B\bmod w\ge m-1$. If $K\le2m$, at most one such item fits. For $w=K-1\ge m$ the remainder is $2m\bmod w$, since $B=(m+1)(K-1)+2m$. At $w=m$ the remainder vanishes. For $m<w<2m$ it is $2m-w$, at least $m-1$ exactly when $w=m+1$. Thus $K=m+2$ is the sole possibility in this range.

At $K=2m+1$, only $2m$ or $m+m$ could be used and both fail the remainder condition. For $K\ge2m+2$ the single weight $K-1$ works since the remainder is $2m$. These cases exhaust all $K$.

For $K=m+2$ or $K\ge2m+2$ take
\begin{equation}
(K,K),\qquad(K-1,K-1),\qquad(K+1,M/m).
\end{equation}

Choose backup weight $K$. The first type scores $M$. The second has remainder less than $K$ and at least $m-1$, so its pure score is at most $M$. The long type scores $M$ and leaves exactly $K-1$. Adding that short item gives $Z=M+K-1$, as required.

In every equality case with a full group, the $m$ long items alone earn $L$, and at least one positive short item from the optimum fits in their remainder. Consequently $H>L$. Since $H\ge L$, equality for $H$ must come from the earlier $K=m$ case. The maximum for $H$ exists by Theorem 4. This completes the proof.

\textbf{Corollary A.4.} For $m,K\ge2$, if density ties are settled in favor of the lightest backup, the value $1+\delta$ of $Z/L$ is attained exactly when $b=m-1$ and $K=m$. Indeed, in a full group equality requires backup weight $K$, although the remaining $K-1$ units contain a lighter item of the same density. Those cases permit only a limiting construction under this tie rule, by the perturbation in Section A.1. The example at $K=m$ has just one short type.

\textbf{Example.} At $B=22$ and $m=3$ take $(5,5),(4,4),(6,20/3)$. Both short densities equal one. Choosing the first yields $L=20$, while the complete rule adds weight four after three copies of weight six and earns $H=Z=24$.

\textbf{Independent check.} For $2\le m\le10$, $2\le K\le2m+5$ and all $0\le b\le m$, the breakpoint test verifies the first row on 1,128 pairs. For the 684 pairs with $\lfloor B/m\rfloor\le14$, the support formula also verifies the second row. Neither count is used in the proof.

\subsection*{A.4. Which greedy comparison applies?}

In~\cite[pp. 38, 42--43]{Kohli1995}, the density-ordered rule repeats the second selected type as many times as possible. A fitting type used this way occupies at least half of the remaining space. At capacity nine, take $(1,1),(5,8)$. The density order starts with the heavy item and uses all four remaining units. Rule $H$ can take only one, giving $H=9$ and $J=Z=12$. The half-remainder estimate therefore does not transfer.

For the total-value rule it is useful to distinguish the order defined using the initial capacity in~\cite[p. 38]{Kohli1995} from updating the capacity in~\cite[pp. 232--233]{Kellerer2004}. The separation examples here and in Section 1 involve only two types, so this distinction cannot change their scores.

\pdfbookmark[1]{Appendix B}{appB}
\section*{Appendix B. The first-order loss at large capacity}

Fix $A\ge2$ and put $R=\lfloor(C-1)/2\rfloor$. For $e\ge A$ write $r_e=C\bmod e$. Set $I_e=1$ when $R\bmod e\ne0$ and either $e=A$ or $r_e=e-1$. Set $I_e=0$ otherwise.

\textbf{Proposition B.1.} Define the integer
\begin{equation}
\kappa=C-2R+\min_{A\le e\le2A+1}\{2e-r_e+2I_e\}.
\end{equation}

As $C$ tends to infinity through the integers,
\begin{equation}
\Gamma(C,A)=\frac32-\frac{\kappa}{2C}+O_A(C^{-2}).
\end{equation}

In particular the leading correction can be evaluated with only $A+2$ choices, without enumerating supports.

\textbf{Proof.} Use Theorem 6. For any candidate with largest weight $d$ and any $e$ in its support, let $\pi_e$ be the largest support weight at most $r_e$, or zero. Index prices here by weight, with $v_0=0$. From the recursion, uniformly over the finitely many supports,
\begin{equation}
\frac{v_e}{e}=\frac{1-v_{\pi_e}}{C-r_e}
=\frac1C+\frac{r_e-\pi_e}{C^2}+O_A(C^{-3}).
\end{equation}

Choose a densest weight $e$. The residual packing uses at most $R-d$ weight. If $d=e$, $\pi_e=0$ and $I_e=1$, its support can only be $\{e\}$. Indeed, $e=A$ precludes a smaller type, and when $r_e=e-1$ every smaller one would fit. In this case at least one unit is unused. Otherwise $2d+\pi_e\ge2e+2I_e$, since any positive $\pi_e$ is at least two. Multiplication by the available weight, reduced by one in the singleton case just noted, gives the claimed upper estimate. We may ignore $e>2A+1$ since $2e-r_e\ge e+1>2A+2$, whereas $e=A$ costs at most $2A+2$.

Conversely, for each tested $e$ take just $e$ if $R\bmod e=0$. Otherwise use $\{e,e+1\}$ if $I_e=1$, and $\{e-1,e\}$ if $I_e=0$. In every case $d=e+I_e$ and $\pi_e=0$. For large $C$, fill $R-d$ exactly using fewer than $e$ copies of the neighbor to match the residue modulo $e$, and copies of $e$ for the rest. Replacing the neighbor density by $v_e/e$ costs only $O_A(C^{-2})$. Add the heavy item as in step 2 of Theorem 6. This construction precedes the cutoff in step 3 and works even when the neighbor exceeds it. This gives the matching estimate.

\textbf{Consequence for restarts.} Let $G$ denote the largest probability loss at a fixed positive cost $\tau=A-1$ and deadline $B=C-\tau$. The derivative of $(1-1/x)x^{-1/(x-1)}$ at $x=3/2$ is $16\ln(3/2)/27$. Corollary 13 therefore gives
\begin{equation}
G=\frac{4}{27}-\frac{8\ln(3/2)}{27}\frac{\kappa}{C}+O_A(C^{-2}).
\end{equation}

\subsection*{B.1. A closed expression for unit restart cost}

\textbf{Proposition B.2.} Suppose $A=2$ and $C>8$. Put $R=\lfloor(C-1)/2\rfloor$. Then $\Gamma(C,2)-1$ is given by Table~\ref{tab:12}.

\begin{table}[!htb]
\centering\small
\caption{Exact excess over one for $A=2$ and $C>8$.}\label{tab:12}
\begin{tabular}{@{}lc@{}}
\toprule
Capacity & Exact excess over one \\
\midrule
$C\equiv4\pmod{12}$ & $4/C+(R-7)/(C-1)$ \\
$C\equiv8\pmod{12}$ & $(R-3)/(C-2)$ \\
All other residues & $(\lfloor R/2\rfloor-1)/\lfloor C/2\rfloor$ \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Proof.} In Theorem 6 we have $d\le4$. Write $V_2$ for the last row, achieved by $d=2$. For even $R$, any $d\ge3$ gives at most $(R-3)/(C-2)<V_2$ by step 3. For odd $R$ and $d=4$, the density of any survivor is at most $1/(C-3)$, so $(R-4)/(C-3)<V_2$ if $C$ is odd. If $C$ is even and $R$ odd, $4$ divides $C$, so the density bound improves to $1/(C-2)$ and again $(R-4)/(C-2)<V_2$.

This leaves $d=3$ with odd $R$. For odd $C$, if $C\bmod3\le1$, the best density is at most $1/(C-1)$. If $C\bmod3=2$ and weight two is present, the normalized price of a three is reduced to $(1-2/(C-1))/\lfloor C/3\rfloor$. Its density is again at most $1/(C-1)$. Without twos the residual capacity $R-3$ leaves two units unused since $R\bmod3=2$. None of these cases beats $V_2$.

When $4$ divides $C$, equality with $V_2$ is already best when $3$ divides $C$. When $C\equiv8\pmod{12}$, the residual $R-3$ is divisible by three. Pure threes attain the largest possible density $1/(C-2)$. When $C\equiv4\pmod{12}$, twos and threes have densities $1/C$ and $1/(C-1)$. Leaving even one unit unused gives at most $(R-4)/(C-1)<V_2$. Exact filling requires at least two twos. Use exactly two, then fill with threes. For $C\ge28$ the support $\{2,3\}$ qualifies. At $C=16$ this value is $V_2$ itself.

For example $\Gamma(28,2)=86/63$ and $\Gamma(40,2)=183/130$. The first nontrivial residue class can require three types even at unit cost.

\textbf{Checking the first exceptional residue.} At $C=28$, $R=13$. Take the menu $(2,9),(3,14),(15,112)$. The three main tests all yield $126$. The residual budget after the heavy item and a three is ten. Two twos and two threes earn $46$, giving the ratio $172/126=86/63$. With only two types, step 1 bounds any packing without a heavy item. A packing with a heavy item and at least two light items meets the same bound by deleting the heavy item and one copy of the only light type. For $d=2,3,4,5,6$ the five excesses are $5/14,1/3,2/7,1/5,1/4$, all strictly below $23/63$.

\pdfbookmark[1]{Appendix C}{appC}
\section*{Appendix C. Exact cutoffs for two weights}

Two computations complement Theorem 12. The first evaluates both $\Gamma_2$ and $\Gamma$ at a given small capacity. The second determines precisely when two weights suffice uniformly in the capacity. Throughout this appendix $R=\lfloor(C-1)/2\rfloor$. For $C>4A$ put
\begin{equation}
P=2\lfloor R/A\rfloor,\qquad S=\frac12-\frac1P,\qquad
L(x)=\frac12-\frac{x+2}{2x(x-1)}.
\end{equation}

Thus $P$ is the largest even integer strictly below $C/A$. The single-light-type formula in Section 7.1 gives $\Gamma_2-1\le S$. Indeed $k=\lfloor R/u\rfloor\le P/2$ and $\lfloor C/u\rfloor\ge2k$.

\subsection*{C.1. Two candidate weights at small capacity}

\textbf{Proposition C.1.} Suppose $4A<C\le A^{3/2}$. Then $\Gamma_2=1+S$. For $P=4$ this is also $\Gamma$. For $P\ge6$ put
\begin{equation}
v=\max\{A,\lfloor C/(P+1)\rfloor+1\},\qquad
\mathcal V=\{v,v+1+((C-v)\bmod(P-1))\}.
\end{equation}

For $u\in\mathcal V$ with $Pu<C$, set
\begin{equation}
\nu=C-Pu,\quad b=\lfloor\nu/(P-1)\rfloor+1,\quad
j(u)=\min\{P/2-1,\lfloor(\nu-1)/(2b)\rfloor\}.
\end{equation}

Then, writing $j_*=\max(\{1\}\cup\{j(u):u\in\mathcal V,\ Pu<C\})$,
\begin{equation}
\Gamma=1+\max\left\{L(P-2),\, S+\frac{j_*-1}{P(P-1)}\right\}.
\end{equation}

These formulas take a constant number of arithmetic operations on integers of $O(\log C)$ bits.

\textbf{Proof.} The choice $v$ has $Pv<C$ and $\lfloor C/v\rfloor=P$, since $C>P(P+1)$ and $PA<C$. Hence the singleton achieves $S$. In Section 6.1, if more than one light type is needed, $p$ is even, $6\le p\le P$, and $Y\le L(p)$. This proves the case $P=4$. Since $L$ increases, all $p<P$ give at most $L(P-2)$. This value is feasible at $q=P-3$ in the comparison of Section 6.1, which only needs $C\ge(q+2)^3$ and $y\ge A$.

For $p=P$, the same proof either bounds $Y$ by $V_{P-3}=L(P-2)$ or leaves exactly two light types with quotients $P,P-1$. For given $u$ the least eligible second weight is
\begin{equation}
w=\lfloor(C-u)/(P-1)\rfloor+1=u+b .
\end{equation}

Indeed $u-P+1\le C-(P-1)w<u$. The two pure prices coexist. Taking $j$ copies of $w$ including the companion, and $P/2-j$ of $u$, requires $2jb<\nu$ and $j\le P/2-1$. After reserving the companion the gain is $S+(j-1)/(P(P-1))$. For $j\ge2$ it remains to minimize $(P/2-j)u+jw$ over $v\le u<C/P$. It increases by $(P/2-j)(P-1)-j>0$ over each period $P-1$. Within the first period it increases between successive drops of $w$. The first drop is at the second member of $\mathcal V$. Thus the two tests suffice.

\subsection*{C.2. An envelope for arbitrary capacities}

Recall that $E_2(A)=\max_{C\ge A}\Delta_2(C,A)$. The maximum exists since the errors tend to zero. We first give a bound independent of $A$.

\textbf{Lemma C.2.} For every $C>4A$, $\Gamma-1\le S+1/28$.

\textbf{Proof.} Consider the residual items counted with multiplicities, but without the companion. There are $n\le P/2-1$ of them. Let $q_i=\lfloor C/w_i\rfloor$, $l=\min_i q_i\ge4$, and $x_i=1/(q_i+1)$. The companion has the largest used weight, so
\begin{equation}
\sum_i x_i+\frac1{l+1}<\frac12,\qquad
Y\le\sum_i\frac1{q_i}=\sum_i\frac{x_i}{1-x_i}.
\end{equation}

For $l\le P-3$ the right side is less than $(1+1/l)(1/2-1/(l+1))=1/2-1/(2l)\le L(P)$. For $l\ge P-1$, if $n=P/2-1$, at least one quotient must be at least $P$ by the strict inequality. Hence $Y\le(P/2-2)/(P-1)+1/P=L(P)$, also true at smaller $n$. In both cases $L(P)-S\le1/28$ by Section 6.1.

Suppose $l=P-2$. Relax the $x_i$ to a box $[0,1/(P-1)]$ with total at most $1/2-1/(P-1)$, appending zeros if necessary. By convexity we may transfer mass between two interior coordinates until one reaches an endpoint, without decreasing the objective. Filling the box up to the total bound thus gives $P/2-2$ full coordinates and one half-full coordinate. Therefore
\begin{equation}
Y-S\le\frac1{2P-3}-\frac2{P(P-2)}\le\frac1{28}.
\end{equation}

The last inequality clears to $2P^3-35P^2+174P-168\ge0$. This polynomial is $48,8$ at $6,8$, respectively, and is $2x^3+25x^2+74x+72$ at $P=10+x$.

\subsection*{C.3. Where two weights lose the most}

\textbf{Proposition C.3 (with a finite verification).} Table~\ref{tab:13} gives the exact two-weight thresholds. The last column lists all eight pairs $(C,A)$ with $\Delta_2>1/28$. Each such pair has $\Gamma_3=\Gamma$.

\begin{table}[!htb]
\centering\small
\caption{Peak additive losses from limiting the menu to two weights, and all exceptions to $1/28$.}\label{tab:13}
\begin{tabular}{@{}lccc@{}}
\toprule
$A$ & $E_2(A)$ & One maximizing $C$ & All $C$ with $\Delta_2>1/28$ \\
\midrule
$2$ & $1/126$ & $28$ & none \\
$3$ & $1/12$ & $12$ & $12,24,30$ \\
$4$ & $1/18$ & $48$ & $47,48$ \\
$5$ & $6/143$ & $69$ & $69,70$ \\
$6$ & $8/195$ & $95$ & $95$ \\
$7$ & $7/204$ & $125$ & none \\
$8$ & $4/133$ & $175$ & none \\
$9\le A\le12$ & $1/30$ & $6\max(A,10)+9$ & none \\
$A\ge13$ & $1/28$ & $8\max(A,14)+13$ & none \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Proof.} Below or at $4A$ use Theorem 5. For $C>4A$ the error cannot exceed $1/28$ when $C\ge42A$ by Theorem 10. If $C>P(P+1)$, the singleton $v$ of Proposition C.1 attains $S$ even without the small-capacity assumption, so Lemma C.2 applies. The remaining pairs satisfy
\begin{equation}
P=4,6,\ldots,40,\quad 2\le A\le P,\quad
PA<C\le\min\{(P+2)A,P(P+1),42A-1\}.
\end{equation}

Here $A\le P$ follows from $PA<C\le P(P+1)$. To make the finite part reproducible we give the entire upper-bound calculation. Let $B=\Gamma_2-1$ from Section 7.1 and set the target $B+\eta$ with $\eta=1/28$. Among the $11\,400$ pairs, $3\,230$ have $B<S$. Only $501$ of those have $1/2-A/(2C)>B+\eta$. At the others Lemma C.2 or Section 6.1 suffices.

For an interval of weights starting at $a_0$, initialize $f(t)=0$ for $0\le t\le R$. At each $d=a_0,\ldots,\lfloor R/2\rfloor$ update in increasing order of $t$ by
\begin{equation}
f(t)\gets\max\{f(t),v_d+f(t-d)\},\qquad d\le t\le R-d .
\end{equation}

This is the unbounded packing recursion with slack. Later updates need only the computed prefix because the endpoint $R-d$ decreases. First use $a_0=A$ and $v_d=1/q_d$ with $q_d=\lfloor C/d\rfloor$. For each possible largest weight $d$, one copy and its companion are mandatory, giving the upper bound $v_d+f(R-2d)$ on the gain. Only $27$ pairs still exceed the target under this bound.

For each such pair fix the least used weight $u$ in turn and rerun from $a_0=u$. Take $v_d=1/q_d$ when $C\bmod d<u$ and $v_d=(1-1/q_u)/q_d$ otherwise. This is an upper bound because the cheapest type has price $1/q_u$ in the chosen optimal residual menu and fits the latter remainders. For $d=u$ use the singleton value. For $d>u$ also require a copy of $u$, giving $v_u+v_d+f(R-u-2d)$ when $R\ge u+2d$. Exactly seven pairs remain above the target.

In order of increasing $A$, then $C$, the seven gains above $B$ are
\begin{equation}
1/24,\quad 3/70,\quad 4/99,\quad 1/18,\quad 6/143,\quad 25/616,\quad 8/195.
\end{equation}

All seven bounds are attained. Use $A,A+1$ at pure prices, with counts including the companion respectively $(1,2),(2,2),(2,3),(2,3),(2,4),(2,4),(2,5)$. Add the heavy item at the complementary price. The eighth exception is $(12,3)$ from Theorem 5.

For the smaller peaks at $A=2$ and $7\le A\le12$, put $\eta$ equal to the proposed peak. Check $4A<C<3A/(2\eta)$ by the same procedure, this time omitting the $S$ test. There are $2730$ pairs, $1145$ after the density test, $39$ after the first recursion and none after the second. At $A=2,7,8$ use the same two consecutive light weights with counts $(2,3),(2,6),(3,7)$ at the displayed capacities. For $9\le A\le12$ take $u=\max(A,10)$ and one copy of $u$ and two of $u+2$. The function \texttt{peak\_checks} in \texttt{instances.py} implements both finite calculations with integer-scaled recursions and rational comparisons.

Finally, for $A\ge13$ put $u=\max(A,14)$, $C=8u+13$. Then $P=8$. Weights $u,u+2$ have quotients $8,7$ and both remainders are below $u$. One copy of the first and three of the second fill $R$. Reserving the companion gives $1/8+2/7$ against $S=3/8$. This proves the last row.

Consequently for $1/28\le\varepsilon<1/2$ the exact answer $s_\varepsilon(A)$ is three when $\varepsilon<E_2(A)$ and two otherwise. Maximizing over $A$ gives three below $1/12$ and two from $1/12$ onwards in this interval.

\clearpage
\pdfbookmark[1]{Appendix D}{appD}
\section*{Appendix D. The first capacity requiring five weights at \texorpdfstring{$A=37$}{A = 37}}

\textbf{Proposition D.1.} $T_5(37)=719$. The four-weight gap peaks at exactly two capacities,
\[
 \Delta_4(C,37)=1/2907\quad(C=719,720),\qquad
 \Delta_4(C,37)\le1/3000\quad\text{otherwise}.
\]
We first certify the two values and the first occurrence independently of the menu search. We then use the sweep of Section~7.5 to exclude every other capacity.

\textbf{Lower certificates.} For $C\le225$ use Theorem~8. For every $226\le C\le718$ the file \texttt{anc/first\_five.json} gives weights, profits and a feasible packing. The program computes the profit of that packing divided by the maximum over all primary choices with their best extra item. These lower bounds match the unrestricted upper bounds below. The $493$ certificates use two, three and four weights in $15$, $449$ and $29$ cases, respectively. Only feasibility with at most four weights is needed here.

At $C=719$ the last certificate is
\[
\begin{array}{c|rrrrr}
 w &37&38&41&43&360\\
 v &1/19&1/18&1/17&1/16&15/16\\
 x &1&4&1&3&1
\end{array}
\]
with total packing weight $719$ and $H=1$. With these same prices restricted to weights $38,43,360$, multiplicities $(6,3,1)$ earn $35/24$. Replacing $360$ by $361$ gives the two packings for $720$. The upper certificates below show that for both $C=719$ and $C=720$
\[
 \Gamma_3(C,37)=\Gamma_4(C,37)=\frac{35}{24}
 <\frac{33923}{23256}=\Gamma(C,37).
\]
This proves the first occurrence once we verify the upper certificates.

\textbf{Upper certificates.} Put $R=\lfloor(C-1)/2\rfloor$. By Theorems~4 and~6 and the support argument of Section~7 we can delete a heavy item and a companion worth one together. For at most four types there are at most three residual types. At an optimal vertex the lightest residual weight $u$ has price $1/h$ with $h=\lfloor C/u\rfloor$. Enumerate $37\le u\le\lfloor R/2\rfloor$. For each $w\ge u$ with $2w\le R$ put $q=\lfloor C/w\rfloor\ge4$. Retaining only the possible extra copy of $u$ gives the upper price
\[
 \overline v_w=\frac{1-\mathbf 1_{\{C\bmod w\ge u\}}/h}{q}.
\]
For equal $q$ and equal indicator replace all copies by the smallest representative. This can only reduce the total weight, the largest weight and the support. For $q=h$ use $u$ throughout. For $q=h-1,\ldots,4$ the possible starting points are $\lfloor C/(q+1)\rfloor+1$ and $\lfloor(C-u)/q\rfloor+1$. Keep distinct candidates above $u$ having this quotient and $2w\le R$. Keep at least one copy of $u$ in every nonempty solution. Dropping this condition can weaken the four-type bound.

Start with $u$ alone. For $b\ge u$ and $j\ge1$ the best value at budget $b$ using at most $j$ types and including $u$ is $D_j(b)=\lfloor b/u\rfloor/h$. Use $-\infty$ below $u$. Scan the other representatives in increasing order, keeping $D_1$ unchanged. For a new weight $w$ and $j\ge2$ the best value using it is
\[
 U_j(b)=\overline v_w+\max\{D_{j-1}(b-w),U_j(b-w)\}\quad(b\ge w+u),
 \qquad D'_j(b)=\max\{D_j(b),U_j(b)\},
\]
where $U_j(b)=-\infty$ for $b<w+u$. Without a support limit use the usual update $D'(b)=\max\{D(b),\overline v_w+D'(b-w)\}$ for $b\ge w+u$. Take the largest value at budget $R-w$ over all prefixes and $u$, then add one. Each residual packing is covered at the prefix ending in its largest weight, and each tested budget respects $W+d\le R$. All prices can be scaled by $h\,\mathrm{lcm}(1,\ldots,\lfloor C/37\rfloor)$. The implementation in \texttt{anc/first\_five.py} uses integer arithmetic for the recursion and exact fractions for the comparisons.

\textbf{Excluding other maxima.} Theorem~8 covers $C\le225$. For $C\ge85\,789$ the bound $1792(37/C)^2$ is at most $1/3000$. For $C\ge27\,750$ the three-weight gap is less than $4/(3Q)\le1/500$. In the intervening ranges the two sweeps described below find precisely the exceptions in Section~7.5. At $1181$ and $1182$ repeat the same upper recursion with $R=590$, allowing respectively two residual types and unrestricted support. Both bounds match the displayed packings of Section~7.5.
\clearpage
\section*{Reproducibility}

The source archive contains \texttt{main.tex} and the checks under \texttt{anc/}. From the extracted root run \texttt{python -I -B anc/check.py} with Python 3.10 or later and Lean 4.37.1 with Std. The manifest lists the file hashes. For the code alone, sort the Python and Lean files by case-sensitive basename and write one ASCII line per file containing its lowercase SHA-256, two spaces, the basename and a line feed. The SHA-256 of this list is

{\small\noindent\digest\par}

The Lean files cover the capacity and equality bounds for natural profits, the finite inequality for two scans, parts of the heavy-item reduction, the five-weight example at $720$ and selected discrete comparisons in Sections~6 and~7 and Appendix~C. These include cubic identities, strict margins and the parity argument of Section~7.2. For Section~6.5 they check integer remainder bounds, the conditional compression argument and finite substitution tests. For Proposition~9.1 they check rational inequalities for the derivative ranges and resonance intervals. For Corollary~10.1 they check existence of a peak and its strict endpoint for rational gaps under a quadratic bound and a first positive gap. To pass from natural to real profits in Theorem~1, rounding down $Ng$ gives $NS-B\le S_N\le\rho_B F_N\le\rho_B NF$. The real-price arguments, sieve, exponential sums, asymptotic results and probability statements rely on the written proofs.

The Python scripts use the standard library. The default check covers the numerical examples, the finite step of Proposition~C.3, Appendix~D and a test of the replacement argument with freely chosen $N$ for $16\le A\le512$. Among $129\,964$ triples $(A,C,N)$, $25\,248$ have no hit. All $929\,908$ hits among $5\,591\,928$ candidates permit the replacement. Eight additional tests of $1024$ frequencies each check the resonance split, including ties and open endpoints. These finite tests give no estimate of asymptotic frequency.

\textbf{Capacity sweeps.} Run \texttt{python -I -B anc/check.py -{}-sweeps} for both searches at $A=37$. For $j=3,4$, pass \texttt{-{}-track-three} or \texttt{-{}-track-four} to \texttt{anc/accuracy.py} with \texttt{-{}-all 37} and the indicated \texttt{-{}-epsilon}. Even after a larger support is needed, use at most $j$ types in the screens. Each row starts at $226$. The last four columns count mutually exclusive cases.
\[
\begin{array}{ccrrrrr}
 j&\varepsilon&\text{Last }C&\text{Singleton}&\text{Neighbor}&\text{Pure price}&\text{Full frontier}\\ \hline
 3&1/500&27\,749&20\,430&5\,381&1\,150&563\\
 4&1/3000&85\,788&41\,821&39\,052&3\,217&1\,473
\end{array}
\]

For clarity, here is the screening rule. For a densest used type $e$ the gain is at most $(R-e)/(C-r_e)$. Subtract one from the numerator if $e$ does not divide $R$ and either $e=A$, or $r_e=e-1$ and $A(R-e)\ge C$. Indeed, a heavier companion or a packing using only $e$ costs at least one unit in that case. Otherwise a lighter item worth at least $A/C$ can be added to the main-type test. Maximize the resulting bound over $A\le e\le\min(4A-4,\lfloor R/2\rfloor)$. Compare it with feasible gains using one light type or a maximizing $e$ and a neighbor. The optional pure-price relaxation in Appendix C gives a second upper bound. Its packing supplies a lower bound only after actual repricing and checking the number of types. The archive records the precise tie conventions.

\section*{Acknowledgements}

{\noindent\hyphenpenalty=10000 This research was conducted using PangpangResearch, an autonomous research platform developed by Haining Yin.\par}

\section*{Use of AI and scope of human review}

The author used OpenAI Codex to explore conjectures, develop and check proofs, search the literature, and write Python and Lean code. AI assistance also included numerical checks, drafting, translation and typesetting. The author reviewed the research direction and main conclusions of the first version and has not independently verified every step of every proof. The author is responsible for reviewing all AI-assisted content and for the accuracy and integrity of the entire work.

\clearpage\setlength{\bibsep}{4.8pt plus .35pt minus .35pt}

\end{document}